\documentclass[11pt,reqno]{amsart}
\usepackage{amssymb,tikz,booktabs,array,longtable}
\usepackage[margin=1.12in]{geometry}
\usepackage[colorlinks=true,citecolor=blue,linkcolor=blue,urlcolor=blue]{hyperref}
\newtheorem{thm}{Theorem}

\begin{document}
\title[Breaking the $q^2$ barrier for Liouville signs]{Breaking the $q^2$ barrier for Liouville signs\\ in arithmetic progressions}
\newtheorem{lem}{Lemma}[section]
\newtheorem{prop}[lem]{Proposition}
\author{EntropyOutOfEntropy}
\thanks{\emph{Email} \href{mailto:maradona20200204@gmail.com}{\texttt{maradona20200204@gmail.com}}.}
\date{December 26, 2026}
\begin{abstract}
Let $B(q)$ be the least cutoff by which both signs of the Liouville function occur in every nonzero residue class modulo the prime $q$. Assuming the generalized Riemann hypothesis for Dirichlet $L$-functions and using OpenAI's local graph estimates for ordinary two-point correlations, we obtain
\begin{equation}
B(q)\ll \frac{q^2}{(\log q)^\gamma},
\qquad \gamma:=\frac{1}{6\,912\,000\,000\,000}.
\end{equation}
The explicit logarithmic saving gives $B(q)=o(q^2)$ and thus breaks the quadratic barrier in order of magnitude. A character modulo $q^2$ absorbs the reciprocal phase. Our contribution is to use the same amplified correlation in two coordinate systems. Dividing its fully divisible term by the amplifier $bd$ restores the original shift $q$. Passing to residue rows divides the displacement $qbd$ by $q$ and gives the fixed-step graph. A moving-shift estimate controls the remaining terms.

\end{abstract}
\maketitle
\section{Notation and constants}
All logarithms are natural. The asymptotic variable is the prime modulus $q$.
For $a\in(\mathbb Z/q\mathbb Z)^\times$ and $\sigma\in\{-1,1\}$, define
\begin{equation}
 B_\sigma(a,q):=\min\{n\ge1:n\equiv a\pmod q,\ \lambda(n)=\sigma\},
 \qquad B(q):=\max_{a,\sigma}B_\sigma(a,q).
\end{equation}
An empty minimum is interpreted as $+\infty$. Thus $B(q)$ is the least
cutoff by which both signs appear in each nonzero residue class.
\begin{center}
\small
\begin{tabular}{@{}lp{0.71\linewidth}@{}}
\toprule
Symbol & Meaning\\
\midrule
$q,a,\lambda$ & Prime modulus, nonzero residue class, and $\lambda(n):=(-1)^{\Omega(n)}$.\\
$n,m,r$ & Integer argument, row coordinate, and its residue in $n=r+qm$.\\
$\Omega,\omega$ & Numbers of prime factors counted with and without multiplicity.\\
$\sigma,B_\sigma(a,q),B(q)$ & Sign, first occurrence in class $a$, and uniform cutoff defined above.\\
$D,r_d$ & Multiplier cutoff and least positive representative of $a/d\bmod q$.\\
$Q_q,\psi_c,f_c$ & Fermat quotient, its character modulo $q^2$, and $\lambda\psi_c$ (Section 3).\\
$R_q$ & Maximum normalized correlation of $f_c(n)$ and $f_c(n+q)$ (Section 3).\\
$c$ & Frequency modulo $q$.\\
$L$ & Auxiliary scale in $((\log q)^{1/A},(\log q)^{1/A}+1)$.\\
$J,k$ & Number of prime slots $\lfloor\log L/(1200W_0)\rfloor$ and moment index $\lfloor L\rfloor$.\\
$\eta,K$ & Logarithmic bin width $e^{-J}$ and truncation parameter $e^{4J}$.\\
$d,b,u(b)$ & Prime-slot product, squarefree padding divisor, and weight $4^{\omega(b)}$, where $\omega$ counts distinct prime factors.\\
$j,T_j$ & Bin index and cutoff $qe^{j\eta}$.\\
$i,V_i,V_*$ & Slot index, its reciprocal prime mass, and $\prod_{i=1}^J V_i$.\\
$z$ & Product of the slot primes selected from reciprocal terms.\\
$\mathbf1_{p\mid n}$ & Indicator that the prime $p$ divides $n$.\\
$x$ & Scaled variable $\gamma\log\log q$ for the saving curve.\\
$\ell_i,p_1,p_2$ & Line vertices and transition points in the graph example.\\
$O,\ll,o$ & Bounded ratio, upper bound up to a constant, and vanishing ratio, respectively.\\
\bottomrule
\end{tabular}

\medskip
\begin{tabular}{@{}llp{0.51\linewidth}@{}}
\toprule
Constant & Value & Calculation or role\\
\midrule
$C_1$ & $9501$ & $6\cdot23\cdot25+11\cdot22\cdot25+1$.\\
$A$ & $9600$ & Chosen above $C_1+20=9521$.\\
$C_2,C_3$ & $2.83,\ 2.84$ & $\sqrt8<C_2<C_3$ for the trace and compression.\\
$W_0$ & $600000$ & Chosen above $e^{12}(2.84/1.49)^2=591286.449\ldots$.\\
$\gamma$ & $1/6\,912\,000\,000\,000$ & $1/(1200\cdot9600\cdot600000)$.\\
\bottomrule
\end{tabular}
\end{center}
\begin{center}\small
\begin{tabular}{@{}lp{0.63\linewidth}@{}}
\toprule
Auxiliary notation & Meaning in the estimates below\\\midrule
$e(t),\alpha,\beta,\xi$ & Additive character $\exp(2\pi i t)$, two frequencies and an approximation error.\\
$Y_i,\mathcal P_i,\mathcal Q$ & Slot endpoints, prime slots and padding primes.\\
$D,Y,F_r,G_r$ & Local product scale in Section 4, summation cutoff and row sums with original and extended cutoffs.\\
$u,s,M,g,M_g$ & Rational numerator and denominator, modulus $qs$, common divisor and quotient $M/g$.\\
$P,Q,\nu,\chi$ & Sieve endpoints, prime divisor count in that interval and a Dirichlet character.\\
$U,V,T$ & Local factor scales and a summation endpoint.\\
$I,\mathcal Z,B(\alpha),\mathfrak E$ & Selected slots, their restricted products, reciprocal exponential sum and its large-value set.\\
$\Lambda,\|\cdot\|$ & Von Mangoldt function and distance to the nearest integer for a real argument.\\
$\mathcal D,\mathcal P,\omega_{\mathcal P}$ & Full slot products, union of prime slots and number of distinct divisors from that union.\\
$A_d,\mathcal W,S$ & Centered weight, padding divisor sum and its reciprocal mass.\\
$R_j,\mathcal S_j,S_0$ & Lower bin endpoint, admissible pairs and total retained mass.\\
$F,C_j,C_j^\circ$ & Original, amplified and truncated correlations.\\
$o_p,\rho_j,\tau_j$ & Row origin, padding weight fraction and edge cutoff.\\
$\mathsf H,\mathsf A_d,\mathsf E$ & Nonbacktracking matrix, symmetric edge matrix and vertex projection.\\
$U_r,V_r,{}^*,\|\cdot\|_{\rm op}$ & Endpoint vectors, conjugate transpose and operator norm.\\
\bottomrule
\end{tabular}\end{center}
\begin{center}\small
\begin{tabular}{@{}lp{0.63\linewidth}@{}}
\toprule
Further notation & Meaning and scope\\\midrule
$p,\varepsilon,\asymp$ & A prime, an arbitrary positive exponent, and two-sided bounds up to positive constants.\\
$[1,q-1],n^{-1},\overline{f_c}$ & Integer representatives, inverse modulo $q$ in the phase, and complex conjugate.\\
$d',v,t,x,y$ & Remaining slot product, rescaled integer, residual factor after prime extraction, and two factors in the bilinear sum.\\
$h,\phi_r,n'$ & Graph step multiplier, row coordinate map and arrival vertex. In the spacing estimate $h$ is a positive difference.\\
$\omega_{\mathcal Q},\mathcal S_j$ & Count of distinct padding primes dividing an integer and the pairs in bin $j$.\\
$R_p,a_p$ (decoder) & Sampled and target residues modulo $p$. The bin endpoint $R_j$ uses a bin index instead.\\
$U_p,Z_p,B_0$ & Independent uniform jitter, randomized coordinate, bits per prime.\\
$w_p,\widehat R_p$ & Binary word as an integer and its decoded residue.\\
$x_i,\bar x_i,*$ & Bit of weight $2^i$, its negation and a free bit in Figure~\ref{fig:bridge}.\\
$d_{\rm bit},M_{\rm bit},t_0$ & Boolean depth, circuit size and order of independence.\\
$\mathrm{AC}^0$ & Polynomial-size constant-depth Boolean circuits with unbounded AND and OR gates and negated literals.\\
$\|\cdot\|_\infty,{}^*,\ell^1,\ell^2$ & Supremum norm, adjoint, sum norm and Euclidean norm.\\
\bottomrule
\end{tabular}
\end{center}

\noindent\textbf{Fixed parameters and error exponents.}
The next table supplements the choices of $A,W_0,C_1,C_2,C_3,\gamma$
above. It records explicit numerical parameters. Constants implicit
in $O$ and $\ll$ and the lower threshold for $q$ remain unspecified.

\begin{center}\small
\begin{tabular}{@{}p{0.34\linewidth}p{0.59\linewidth}@{}}
\toprule
Values & Use in the argument\\\midrule
$1/200,\ 6,\ 1200=6\cdot200$ & Slot range, logarithmic spacing and denominator in $J$.\\
$5,\ 4,\ 1.5,\ 1.49$ & Congruence modulus, padding base, limiting slot mass divided by $W_0$ and its lower bound.\\
$1,\ 4,\ 5,\ 12$ & Exponents in $\eta,K,K/\eta$ and the threshold $e^{2\cdot(5+1)}$ for $W_0$.\\
$0.995,\ 2,\ 1/2,\ 5,\ 1/3$ & Exponential scales of $D$, lower prefactor, upper bound for $Y/(qD)$ and lower bound in Lemma~\ref{shift}.\\
$100,\ 40,\ 230,\ 231$ & Major arcs, rational approximation, interval precision and interval count.\\
$0.01,\ 0.95,\ 0.94,\ 0.8$ & Sieve endpoints, sieve saving and row saving.\\
$100,\ 3/4,\ 3$ & Sieve truncation multiplier, principal component exponent and auxiliary error saving.\\
$0.99,\ 3.96,\ 1.05,\ 0.24,\ 1.55$ & Supremum, fourth moment, large-value threshold, measure and major-arc saving.\\
$4/5,\ 4,\ 21/20,\ 1/20$ & Prime sum exponents, moving-shift saving and saving after bin summation.\\
$100,\ 400,\ 6,\ 103$ & Bin, divisor and final vertex cutoff, original vertex cutoff, slot cutoff and block exponent.\\
$2,\ 8,\ 0.9,\ 0.92$ & Exceptional-row exponent, row-sum base, deletion error and segment count exponent.\\
$15,\ 20,\ 2,\ 22,\ 6$ & Bit precision exponent, event depth, decoder depth, total depth and logarithmic size exponent.\\
$11,\ 10,\ 9,\ 20$ & Exponents for correction, individual tests and trace error, then required margin in $A>C_1+20$.\\
\bottomrule
\end{tabular}
\end{center}
\noindent Put $L_0=(\log q)^{1/A}$. Choose $L$ in $(L_0,L_0+1)$
such that $\exp(L^{199/200}e^{6W_0 i})$ is not a prime for any
integer $i\ge0$. This excludes only countably many choices by strict
monotonicity. Thus the intervals in~\cite[Section 2.1]{graph}
and the oppositely half-open prime bands in~\cite{graphcode}
select identical primes. For large $q$, $L^A/2\le\log q<L^A$
since $A$ is fixed. Set
\begin{equation}
 J:=\left\lfloor\frac{\log L}{1200W_0}\right\rfloor,
 \quad k:=\lfloor L\rfloor,\quad \eta:=e^{-J},\quad K:=e^{4J}.
\end{equation}
\section{Introduction and related work}
Ford and Radziwi{\l}{\l}~\cite[Theorem 1]{ford} proved
$B(q)\ll_\varepsilon q^{5/2+\varepsilon}$ for each $\varepsilon>0$.
Matom\"aki and Ter\"av\"ainen~\cite{mt} treated the more general problem
of prescribing the sign of a multiplicative function on squarefree
representatives. For Liouville signs their unconditional estimate has
size $q^{2+o(1)}$. For prime moduli, their Theorem 1.2 gives the quadratic scale
under GRH. Indeed their small-prime threshold is bounded, and for
each nonprincipal real character the GRH prime sum estimate gives
reciprocal mass $\tfrac12\log 2+o(1)$ on primes in
$(q^{1/4},q^{1/2}]$ with character value $1$, by partial summation.
For the principal character the mass tends to $\log 2$.
This excludes their exception for $\lambda$ with their parameter
$Q_1$ a sufficiently large fixed constant. We ask whether the ratio $B(q)/q^2$ tends
to zero uniformly as $q$ runs through the primes.

\begin{thm}\label{main}
Assume Dirichlet GRH and the local graph estimates of
OpenAI~\cite[Part I]{graph}. For odd primes $q$,
\begin{equation}
 B(q)\ll q^2(\log q)^{-1/(6\,912\,000\,000\,000)}.
\end{equation}
\end{thm}

\subsection{Analytic and combinatorial inputs}
The extended Riemann hypothesis for Dedekind zeta functions in
OpenAI~\cite[Theorem 1.1]{erh} has the Dirichlet consequence stated
in its Corollary 1.2. The accompanying formalization record~\cite{lean}
specifies the primitive character statement. We use Dirichlet GRH
explicitly in Lemma~\ref{major} for a family whose conductors grow
with the prime modulus.

OpenAI's ordinary correlation theorem~\cite{graph} treats fixed affine
forms. Its proof compares finite residue tests with an independent model,
counts paths by a trace expansion and passes from a nonbacktracking
operator to a compressed symmetric operator. Our application needs a
shift $q$ and characters modulo $q^2$ at length $q$. Uniformity in
these parameters is the issue even if the constants for every fixed
pair of forms are known.

\paragraph{Scope of the inputs.}
We use the paper~\cite[Part I]{graph} with $X=\exp(L^A)$, $W=W_0$,
$h=\ell=1$ for its prime supplies and local graph. Our averaging
lengths remain $q$ and $T_j=qR_j$. Its padding
variable $q$ is denoted by $b$ here. We invoke its mass and
rough-number bounds (Lemmas 2.2 and 4.2), the padding and rare-site
estimates (Lemmas 4.5 and 5.3), and the nonnegative argument of
Lemma 4.6. Section~\ref{bridge} checks the finite comparison of
Lemma 3.1 and Corollary 3.2 at our explicit budget.
Section~\ref{traceproof} uses the centering, exceptional-word,
geometry and padding results of Lemmas 5.5--5.6, 6.1--6.5 and
7.1--7.3. In particular we rely on the exceptional-word estimates
without reproving their rank and witness arguments. We refine the
pattern and designation counts and apply Lemmas 8.1--8.2 directly.
Table~\ref{leanmap} gives source links for these comparisons. The numerical constants below do not follow from the statements of
Theorem 5.4 and Proposition 8.3 alone. The moving-shift estimate,
recovery with the twist and comparison of row origins are proved here.

\subsection{Novelty of the argument}
The central construction is the amplified correlation $C_j$ in
\eqref{amp}. Its displacement $qbd$ admits two useful divisions.
On the fully divisible term we divide by $bd$ to recover the original
shift $q$. On a residue row we divide by $q$ to obtain the graph
displacement $bd$. The following identities explain why both operations
can be used to estimate the same sum.

\paragraph{From a missing sign to a multiplicative twist.}
Equation~\eqref{phase} absorbs the reciprocal phase produced by Fourier
expansion into a pair of character values modulo $q^2$. This makes
complete multiplicativity available in the amplification. The reduction
\eqref{cutoff} then allows us to treat all nonzero classes at once by
bounding the single maximum $R_q$ in~\eqref{maximum}.

\paragraph{Recovering the original correlation.}
Equation~\eqref{cancel} cancels the common dilation $bd$ exactly.
The bin restriction in~\eqref{amp} restores the summation length to
within $O(q\eta+1)$ of $q$. When only $bd'$ divides the argument,
\eqref{residual} isolates the remaining factor $z$ in the shift $qz$.
The saving $L^{-21/20}$ in~\eqref{avg} pays for summing over
$O(L/\eta)$ bins. Consequently~\eqref{recovery} recovers $S_0F$
from $\sum_j C_j$ and quantifies the cost of every partial dilation.

\paragraph{Using a fixed-step graph for a growing shift.}
Equation~\eqref{unit} gives $h=1$ by measuring displacements in row
coordinates. Equation~\eqref{row} also transports every divisibility
test along a walk. The interval decoder~\eqref{interval} keeps these
tests within the depth bound~\eqref{depth}, so the finite residue
comparison in~\cite[Lemma 3.1]{graph} applies to the actual row origins.
This gives the compressed norm estimate~\eqref{norm} outside a set of
rows of proportion at most $e^{-2k}$.

\paragraph{Preserving the complex phase and obtaining the saving.}
Equation~\eqref{oriented} uses disjoint endpoint supports to select one
orientation of each edge. It therefore bounds the full complex
correlation by the symmetric graph estimate. Combining the resulting
bin bound~\eqref{bin} with the deletion cost~\eqref{delete} and the
recovery estimate~\eqref{recovery} gives~\eqref{final}. Dividing by
$S_0$ cancels the padding mass $S$ and leaves a factor
$(C_3/(1.49\sqrt{W_0}))^J$ in the spectral term. This factor absorbs
$K/\eta$ and leaves the saving $e^{-J}$, which~\eqref{cutoff} transfers
to the quadratic bound.

\section{From signs to a twisted
correlation}\label{from-signs-to-a-twisted-correlation}

For \(q\nmid n\) put \(Q_q(n):=(n^{q-1}-1)/q\bmod q\) and
\(\psi_c(n):=e^{2\pi i c Q_q(n)/q}\). Extend \(\psi_c\) by zero on
multiples of \(q\). The identities \(Q_q(mn)=Q_q(m)+Q_q(n)\) and
\(Q_q(n+q)=Q_q(n)-n^{-1}\) show that \(\psi_c\) is a character modulo
\(q^2\). With \(f_c:=\lambda\psi_c\), we have \begin{equation}\label{phase}
 f_c(n)\overline{f_c(n+q)}=\lambda(n)\lambda(n+q)e^{2\pi i c n^{-1}/q}.
\end{equation}

For a fixed nonzero class \(a\), let \(r_d\) be the representative in
\([1,q-1]\) of \(a/d\). The integers \(d r_d\) and \(d(r_d+q)\) lie in
class \(a\) and are smaller than \(2qd\). If one sign is missing up to
\(2qD\), then \(\lambda(r_d)\lambda(r_d+q)=1\) for all
\(1\le d\le D<q\). Take a fixed nonzero nonnegative $w\in C_c^\infty((1/2,1))$.
On the standard representatives modulo $q$ put $w_D(d)=w(d/D)$.
For sufficiently large $D<q$ its total mass is $\asymp D$.
Writing $|t|_q$ for distance to $q\mathbb Z$, we have
\[
 \left|q^{-1}\sum_{d\bmod q}w_D(d)e^{-2\pi i td/q}\right|
 \ll (D/q)(1+D|t|_q/q)^{-2}.
\]
Indeed the trivial bound is $O(D/q)$ and the cyclic second
differences have total absolute value $O(1/D)$. Thus the sum of
absolute Fourier coefficients is $O(1)$. Replace $d$ by $a/n$
on the nonzero classes and expand $w_D(a/n)$. By~\eqref{phase}
each frequency $t$, including zero, gives the correlation with
$c=ta\bmod q$. Consequently
\(D\ll q R_q\), where \begin{equation}\label{maximum}
 R_q:=q^{-1}\max_{c\bmod q}\left|\sum_{1\le n<q} f_c(n)\overline{f_c(n+q)}\right|.
\end{equation} Once \(R_q=o(1)\), choosing \(D\) a sufficiently large constant times
\(1+qR_q\) yields
\begin{equation}\label{cutoff}
 B(q)\ll q+q^2 R_q .
\end{equation}

\section{The analytic estimate for moving shifts}
Put $e(t):=\exp(2\pi i t)$. In this section $D$ denotes a local scale,
$\tfrac12\exp(L^{0.995})\le D\le\exp(2L)$, independent of the multiplier
cutoff in the preceding section. Define
\begin{equation}
 Y_i:=L^{199/200}e^{6W_0i},\quad
 \mathcal P_i:=\{p\equiv1\bmod5:Y_{i-1}\le\log p<Y_i\},\quad
 \mathcal Q:=\{p\le e^L:p\not\equiv1\bmod5\},
\end{equation}
where $p$ runs over primes, $0\le i\le J$ for $Y_i$ and $1\le i\le J$
for the slots. These are the sets of~\cite[(2.1)]{graph} with both
fixed progression parameters equal to one.

\begin{lem}\label{major}
For $0<Y\le5qD$ put
$F_r(\alpha):=\sum_{m\ge0,\ r+qm\le Y}f_c(r+qm)e(m\alpha)$.
If $\alpha=u/s+\xi$, $1\le s\le L^{100}$ and $|\xi|\le L^{100}/D$,
then under Dirichlet GRH
\begin{equation}\label{ma}
 \sum_{r=1}^q|F_r(\alpha)|\ll qD L^{-0.8}
\end{equation}
uniformly in the frequency $c$.
\end{lem}
\begin{proof}
Split each row modulo $M:=qs$. On each subclass the rational phase is
constant and the remaining phase is $e(n\xi/q)$ times a constant.
Group by $g:=(n,M)$, write $n=gm$ and $M_g:=M/g$. The terms divisible
by $q$ vanish, so $g\mid s$ and $(m,M_g)=1$.
For $c=0$ first subtract the mean on the unit group. The removed
component has $\ell^1$ norm
$\left|\sum_{m\le Y/g,(m,M_g)=1}\lambda(m)e(gm\xi/q)\right|$.
The identity $\lambda(n)=\sum_{a^2b=n}\mu(b)$ and the RH
Mertens bound (Littlewood's criterion) give the estimate $\sum_{m\le t}\lambda(m)\ll_\varepsilon t^{1/2+\varepsilon}$
since $\sum_a a^{-1-2\varepsilon}<\infty$. Thus
inclusion-exclusion and partial summation cost at most a divisor factor
times $1+|\xi|Y/q$ beyond the square-root estimate. The total is
$O(q^{3/4})$ since $s,D=q^{o(1)}$. Subtracting the mean has
$\ell^1$ operator norm at most two.

Let $P:=\exp(L^{0.01})$, $Q:=\exp(L^{0.95})$ and let $\nu(m)$ count
distinct prime divisors in $[P,Q]$. The numbers with no such factor
cost $O(qD\log P/\log Q)$ by inclusion-exclusion truncated at the
first even order above $100\log L$ and Mertens' product estimate.
Indeed $P>s$, so these divisibility tests on $m$ are the same on
$n$, and the sieve is applied just once to $n\le Y$. With
$H=\sum_{P\le p\le Q}p^{-1}=0.94\log L+O(1)$ the omitted
product tail is bounded by $\sum_{i>100\log L} H^i/i!\ll L^{-100}$.
The rounding error is $(1+Q)^{O(\log L)}=q^{o(1)}$.
Multiples of squares of these primes cost $O(qD/P)$. Elsewhere insert
$1=\sum_{P\le p\le Q,\ p\mid m}(1+\nu(m/p))^{-1}$.
The inserted weight lies in $[0,1]$ on the discarded integers, since
for $\nu(m)>0$ each of its $\nu(m)$ summands is at most $1/\nu(m)$.

Split $[P,Q]$ into intervals of ratio at most $1+L^{-230}$.
On one interval with left endpoint $U$ put $m=pt$, freeze $p$ at
$U$ in the cutoff and phase, and write $T:=Y/(gU)$. The total error
is $\ll L^{-230}(1+L^{100})qD(1+\log s)(1+\log L)+sQ$.
For a character $\chi$ modulo $M_g$ the Fourier coefficient now
factors, up to a unit scalar, as
\begin{equation}
 \left(-\sum_{p\ {\rm in\ interval}}\psi_c(p)\chi(p)\right)
 \left(\sum_{t\le T}\frac{f_c(t)\chi(t)e(gUt\xi/q)}{1+\nu(t)}\right).
\end{equation}
For $c\ne0$ the $q$-component of the first character is nonprincipal,
since $\psi_c(1+q)=e(-c/q)$ while the $q$-component of $\chi$ factors
modulo $q$. For $c=0$ we removed the principal coefficient.
The product character has conductor dividing $q^2s/g$.
For a primitive nonprincipal character $\chi^*$ of conductor $f$,
Dirichlet GRH gives uniformly
\[
 \sum_{p\le x}\chi^*(p)\log p\ll\sqrt{x}\log^2(2fx).
\]
Indeed, use the truncated explicit formula for
$\sum_{n\le x}\chi^*(n)\Lambda(n)$ at a half-integer $x$ and
height $\asymp x$ (see~\cite{explicit} for the explicit formula
and zero count). The truncation error is $O(\log^2(2fx))$.
The zeros with $j\le|\Im\rho|<j+1$ number
$O(\log(f(j+2)))$ and each contributes
$O(\sqrt{x}/(1+j))$ under GRH. Summing over $0\le j\ll x$ gives
the stated bound, since removing prime powers costs
$O(\sqrt{x}\log^2(2x))$. Moving to a neighboring half-integer
does not change the integer cutoff. The removed Euler factors of
an induced character have primes dividing $qs$, outside $[P,Q]$.
Partial summation and subtraction at the endpoints therefore
bound the prime sum by $O(\sqrt U\log^2(q^2sU))$.
The character average of the
squared second factor is at most $T(1+T/M_g)$ by counting
pairs $t,t'\le T$ congruent modulo $M_g$. Parseval for the
unnormalized coefficients divides the sum of squares by
$\varphi(M_g)$, and passage to the site $\ell^1$ norm costs at
most $\sqrt{\varphi(M_g)}$ times the site $\ell^2$ norm. Thus Cauchy--Schwarz bounds the
$\ell^1$ contribution by
\begin{equation}
 \ll \log^2(q^2sU)\sqrt{U(M_g+T)T}
 \ll (\log q)^2\frac{qD}{g}\left(\sqrt{s/D}+U^{-1/2}\right).
\end{equation}
Both $P$ and $D$ dominate every fixed power of $L$, so summing over
$g$ and $O(L^{231})$ intervals costs $O(qDL^{-3})$. The sieve error
$O(qDL^{-0.94})$ gives~\eqref{ma}.
\end{proof}

\begin{lem}\label{shift}
Let $\mathcal Z$ consist of all products of one prime from each slot
in a nonempty set $I\subseteq\{1,\ldots,J\}$, restricted to a subinterval
of $[D,2D)$. For $qD/3\le Y\le2qD$,
\begin{equation}\label{avg}
 \frac1Y\left|\sum_{v\le Y}\sum_{z\in\mathcal Z}
 \frac{1}{z}\,f_c(v)\overline{f_c(v+qz)}\right|\ll L^{-21/20}.
\end{equation}
\end{lem}
\begin{proof}
Put $B(\alpha):=\sum_{z\in\mathcal Z}\frac{1}{z}e(z\alpha)$. The rough-number
estimate~\cite[Lemma 4.2]{graph} gives $\|B\|_\infty\ll L^{-0.99}$
and $\int_0^1|B|^4\ll D^{-1}L^{-3.96}$. Thus
$\mathfrak E:=\{\alpha:|B(\alpha)|>L^{-1.05}\}$ has measure
$O(D^{-1}L^{0.24})$.

Outside the arcs in Lemma~\ref{major}, Dirichlet approximation to
$\alpha$ or $\alpha+j/5$ for $0\le j<5$ gives a reduced fraction
of denominator $L^{40}<s\le D/L^{40}$ and error at most $s^{-2}$.
Indeed take the approximation parameter $\lfloor D/L^{40}\rfloor$.
If $s\le L^{40}$, subtracting $j/5$ gives a denominator at most
$5L^{40}$ and error at most $2L^{40}/D$, inside the stated arcs.
For one slot, additive orthogonality modulo five and the prime sum
bound of Vinogradov--Vaughan~\cite[Theorem 7]{bell} give, for such
a phase $\beta$ and $D\le T\le2D$,
\begin{equation}
 \left|\sum_{n\le T}\Lambda(n)e(\beta n)\right|
 \ll(T/\sqrt s+T^{4/5}+\sqrt{Ts})\log^4(2T).
\end{equation}
Removing prime powers and summing by parts gives $B(\alpha)\ll L^{-3}$.
For several slots split off one prime $x$ and call the remaining
product $y$. The disjoint slots give coefficients of modulus at most
one. On a dyadic rectangle $x\asymp U,y\asymp V$, $UV\asymp D$,
Cauchy--Schwarz in $x$ bounds the squared unweighted exponential
sum with the product interval imposed by
\begin{equation}
 \ll U^2V+UV\sum_{1\le h\le2V}\min(U,\|\alpha h\|^{-1})
 \ll (UV)^2(U^{-1}+V^{-1}+s^{-1}+s/(UV))\log(2D).
\end{equation}
Indeed, on blocks of length $\lfloor s/2\rfloor$ the phases have
spacing at least $1/(2s)$ modulo one, since the difference
of two indices is less than $s/2$ and $|\alpha-a/s|\le s^{-2}$.
Each block thus contributes $O(U+s\log(2s))$ to the sum over $h$,
and there are $O(1+V/s)$ blocks. For fixed $y,y'$ the two product
restrictions intersect in an interval of $x$, so the geometric sum
bound still applies. Both sides of the rectangle
have scale $\gg\exp(L^{0.995})$. Partial summation and addition of
$O(L^2)$ rectangles again give $B(\alpha)\ll L^{-3}$.

Hence $\mathfrak E$ lies on the major arcs. Let $G_r$ have the same
definition as $F_r$ with cutoff $Y+2qD$. The sum inside~\eqref{avg}
equals $\int_0^1 B(\alpha)\sum_r F_r(\alpha)\overline{G_r(\alpha)}
\,d\alpha$ by orthogonality along each row. Indeed, writing $v=r+qm$ and denoting the second row index by $m'$, the integral of $e((z+m-m')\alpha)$ selects $m'=m+z$. The coefficient $1/z$ is unchanged, and $v+qz\le Y+2qD$ lies within the extended cutoff. Outside $\mathfrak E$,
Parseval and Cauchy--Schwarz give $O(qDL^{-1.05})$. On $\mathfrak E$,
use~\eqref{ma} and $|G_r|\ll D$ to obtain
$O(D^{-1}L^{0.24}L^{-0.99}D\cdot qDL^{-0.8})=O(qDL^{-1.55})$.
Division by $Y$ proves the claim.
\end{proof}
\section{Amplification and recovery of the original correlation}
Put $u(b):=4^{\omega(b)}$, $V_i:=\sum_{p\in\mathcal P_i}1/p$ and
$V_*:=\prod_{i=1}^J V_i$. Let $\mathcal D$ be the products of one prime from every slot.
Throughout this section $b$ runs through squarefree integers supported
on $\mathcal Q$, including $1$. Put
\begin{equation}
 S:=\sum_b u(b)/b,\quad \mathcal W(n):=\sum_{b\mid n}u(b)
 =5^{\omega_{\mathcal Q}(n)},\quad
 A_d(n):=\prod_{p\mid d}(\mathbf1_{p\mid n}-1/p).
\end{equation}
Here $\omega_{\mathcal Q}$ counts distinct prime factors in $\mathcal Q$.
For integers $0\le j\le100L/\eta$ let $R_j:=e^{j\eta}$, $T_j:=qR_j$ and
\begin{equation}
 \mathcal S_j:=\{(d,b):d\in\mathcal D,\ \omega(b)\le100\log L,\
 R_j\le bd<e^\eta R_j\}.
\end{equation}
By the mass estimate~\cite[Lemma 2.2]{graph},
$SV_*/2\le S_0:=\sum_j\sum_{(d,b)\in\mathcal S_j}u(b)/(bd)\le SV_*$.
For each fixed $c$ compare
\begin{align}
 F&:=\frac1q\sum_{n\le q}f_c(n)\overline{f_c(n+q)},\label{orig}\\
 C_j&:=\frac1{T_j}\sum_{n\le T_j}\sum_{(d,b)\in\mathcal S_j}
 u(b)\mathbf1_{b\mid n}A_d(n)f_c(n)\overline{f_c(n+qbd)}.\label{amp}
\end{align}
The larger shifts in~\eqref{amp} permit a graph estimate. The bin
width ensures that division by $bd$ nearly restores the interval
in~\eqref{orig}.

\begin{prop}\label{recover}
Uniformly in $c$,
\begin{equation}\label{recovery}
 \left|\sum_j C_j-S_0F\right|
 \ll SV_*\left(\eta+q^{-1}+2^J\eta^{-1}L^{-1/20}\right).
\end{equation}
\end{prop}
\begin{proof}
In the expansion of $A_d$, retaining all the indicators forces $bd\mid n$.
Write $n=bdm$. Since $q\nmid bd$, complete multiplicativity gives
\begin{equation}
 \label{cancel}f_c(bdm)\overline{f_c(bd(m+q))}
 =|f_c(bd)|^2f_c(m)\overline{f_c(m+q)}
 =f_c(m)\overline{f_c(m+q)}.
\end{equation}
Now $qe^{-\eta}<T_j/(bd)\le q$. Extending the sum to $q$ and replacing
$q/T_j$ by $1/(bd)$ gives the contribution
$u(b)(F+O(\eta+q^{-1}))/(bd)$.

In each remaining term let $I$ index the reciprocal factors and write
$d=d'z$, where $z$ is the product over $I$. The indicators now force
$n=bd'v$. For fixed $I,b,d',j$ put $Y:=T_j/(bd')$. The contribution is
\begin{equation}
 \label{residual}\frac{(-1)^{|I|}u(b)}{bd'}\,
 \frac1Y\sum_{v\le Y}\sum_{z\in\mathcal Z}
 \frac{1}{z}\,f_c(v)\overline{f_c(v+qz)} .
\end{equation}
For a nonempty bin take $D:=\min\mathcal Z$. Then
$D\le z<e^\eta D$, $e^{-\eta}qD<Y\le qD$ and
$\exp(L^{0.995})\le D\le e^{2L}$ by~\cite[(2.3)]{graph}.
Lemma~\ref{shift} applies because the bin imposes just an interval
on the slot products. For fixed $I,j$ the outside weights sum to at
most $S\prod_{i\notin I}V_i\le SV_*$. The $O(L/\eta)$ bins and at
most $2^J$ choices of $I$ turn $L^{-21/20}$ into the last term
of~\eqref{recovery}.
\end{proof}

\section{A fixed-step graph on each residue row}
Write $n=r+qm$ uniquely with $1\le r\le q$, $m\ge0$. For every
prime $p\le e^L<q$ let $o_p(r):=rq^{-1}\bmod p$. On this row,
\begin{equation}\label{row}
 n\longmapsto n+qbd\quad\Longleftrightarrow\quad m\longmapsto m+bd,
 \qquad p\mid n\quad\Longleftrightarrow\quad o_p(r)+m=0\bmod p.
\end{equation}
Thus the shift parameter and progression modulus in the local graph
of~\cite[Section 5]{graph} are both one. Only the sampling of the
origins has changed.

\begin{prop}\label{transfer}
Fix a bin $j$. Form the symmetric matrices $\mathsf A_d$ and the
projection $\mathsf E$ of~\cite[(5.2) and Section 8]{graph} on the
row block $0\le m<\lceil e^{103L}\rceil$ with origins~\eqref{row}
and the full padding density of~\cite[(4.9)]{graph}.
Except on a proportion at most $e^{-2k}$ of the $q$ rows,
\begin{equation}\label{norm}
 \left\|\mathsf E\left(\sum_{d\in\mathcal D}\mathsf A_d\right)
 \mathsf E\right\|_{\rm op}\le K(C_3\sqrt{W_0})^J .
\end{equation}
\end{prop}
\paragraph{Reduction to a product moment.}
In the independent model multiplication by $q^{-1}$ permutes each
residue coordinate separately and preserves the product law. For
the actual rows, every test $o_p(r)=t\bmod p$ is precisely
$r=qt\bmod p$. This substitution preserves the depth and size of
each Boolean circuit and the absolute coefficient mass of the
finite expansion. With block indices starting at one the origin
becomes $o_p(r)-1$, another allowed translation.

In this section write $M=\lceil e^{103L}\rceil$ for the block size.
The row interval has length $q\ge\exp(L^A/2)$, meeting the threshold
$\exp(L^A/2)$ in the finite residue comparison~\cite[Lemma 3.1]{graph}.
Apply that comparison and its Corollary 3.2 termwise to the expansion
in~\cite[(5.4)--(5.5)]{graph} for the squared Hilbert--Schmidt norm
of the $k$th power of the nonbacktracking matrix $\mathsf H$.
Section~\ref{bridge} justifies the total error $e^{-L^9}$.
We complete the proof in Sections~\ref{traceproof} and~\ref{compress}
using only the graph definitions and the comparison above.

\subsection{From residue tests to a Boolean circuit and back}
\label{bridge}
The graph step and the circuit depth arise in different parts of the
argument. In the convention of~\cite[Section 5]{graph}, a forward edge
has displacement $hbd$. In the original variable its displacement is
$qbd$. Since both endpoints have the same residue $r$, the row map
$\phi_r(n):=(n-r)/q$ satisfies
\begin{equation}\label{unit}
 \phi_r(n+qbd)-\phi_r(n)=bd,\qquad
 q^{-1}(n+qbd)\equiv o_p(r)+m+bd\pmod p .
\end{equation}
Here $q^{-1}$ in the congruence is computed modulo $p$, whereas
$\phi_r$ uses integer division. Applying the same identities successively
transports every walk, including backward steps. Thus $h=1$ in the
row graph. The row index $m$ runs through consecutive integers, so
the auxiliary progression modulus is also one. An edge still spans
$bd$ row positions. The remaining issue is averaging over $r$.

\paragraph{Which events are computed?}
Fix a term of the trace expansion and its walk offsets. The event that
one specified forbidden word occurs is an AND of prime divisibility
tests. Existence of any such word is an OR over the possible words.
Complementing this event tests survival. In the expansion of
\cite[Section 5.2, (5.4)--(5.5)]{graph}, fixing the exact padding
states also fixes the weight cutoffs. Conjoining the resulting local
tests at $2k$ sites gives the published upper bounds of depth $20$
and size $\exp(L^6)$ on residue inputs. This is a uniform upper
bound across the expansion. Only these Boolean events must be
compared. Their numerical coefficients stay outside the circuit.

\paragraph{How is a residue supplied as bits?}
Write $R_p:=r\bmod p$ in $[0,p-1]$. At row position $m$ the test
$p\mid r+qm$ asks whether $R_p=a_p$, with
$a_p:=(-qm)\bmod p$. Assign one independent uniform random variable
$U_p$ on $[0,1)$ to each prime and reuse it at every site. Put
\begin{equation}\label{decode}
 B_0:=\lceil L^{15}\rceil,\quad
 Z_p:=\frac{R_p+U_p}{p},\quad
 w_p:=\lfloor2^{B_0}Z_p\rfloor,\quad
 \widehat R_p:=\left\lfloor\frac{p w_p}{2^{B_0}}\right\rfloor .
\end{equation}
Under the independent residue law, the $Z_p$ are independent uniforms,
so the binary digits of the $w_p$ are independent fair bits.
Only boundary cells can cause a decoding error, of conditional
probability at most $2p\,2^{-B_0}$ per prime. The decoded equality is
\begin{equation}\label{interval}
 \widehat R_p=a_p\quad\Longleftrightarrow\quad
 \left\lceil\frac{2^{B_0}a_p}{p}\right\rceil\le w_p
 <\left\lceil\frac{2^{B_0}(a_p+1)}p\right\rceil .
\end{equation}
For each endpoint, specify the first differing bit and the matching
prefix, including equality as a separate case for a weak inequality.
Comparisons at $0$ or $2^{B_0}$ can be hardwired. Each case is an AND of literals, meaning bits or their
negations. Distribute the two comparisons to obtain an OR of
$O(B_0^2)$ such ANDs. The complement is a union of two outer
intervals and has the same depth bound. These two layers replace
each input in parallel. With unbounded fan-in and negations on the
inputs, the resulting constant-depth Boolean circuit belongs to
$\mathrm{AC}^0$ and satisfies
\begin{equation}\label{depth}
 d_{\rm bit}\le20+2=22,\qquad
 M_{\rm bit}\le \exp(L^6)\,O(B_0^3)\le\exp(2L^6).
\end{equation}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,
 box/.style={draw=blue!55!black,rounded corners=2pt,align=center,
 text width=5.35cm,minimum height=1.14cm,inner sep=4pt,font=\small},
 route/.style={->,thick,blue!65!black},
 gate/.style={draw=blue!65!black,fill=blue!6,rounded corners=3pt,
 minimum height=.60cm,minimum width=1.05cm,font=\small\sffamily}]
\node[box] (n) at (0,0) {\textbf{Integer edge}\\$n=r+qm\longrightarrow n+qbd$\\$12\longrightarrow67$};
\node[box] (m) at (6.45,0) {\textbf{Row edge}\\$m\longrightarrow m+bd$, so $h=1$\\$1\longrightarrow6$};
\draw[route] (n)--(m);
\node[box] (test) at (6.45,-1.88) {\textbf{One divisibility test}\\$p\mid r+qm\iff R_p=a_p$\\$3\mid12\iff r\equiv1\pmod3$};
\node[box] (bits) at (0,-1.88) {\textbf{Binary interval test}\\$p=3,\ a_p=1,\ B_0=3$\\$3\le w_p<6$};
\draw[route] (m)--(test);
\draw[route] (test)--(bits);
\node[font=\small] (word) at (0,-3.15) {$w_p=(x_2x_1x_0)_2$};
\draw[route](bits)--(word);
\node (a) at (-1.28,-3.91) {$\bar x_2,x_1,x_0$};
\node (b) at (1.28,-3.91) {$x_2,\bar x_1$};
\draw[route](word)--(a);\draw[route](word)--(b);
\node[gate] (g) at (-1.28,-4.72) {AND};
\node[gate] (h) at (1.28,-4.72) {AND};
\draw[route](a)--(g);\draw[route](b)--(h);
\node[gate] (or) at (0,-5.78) {OR};
\draw[route](g)--node[left,font=\scriptsize]{$011$}(or);
\draw[route](h)--node[right,font=\scriptsize]{$10*$}(or);
\node[box] (path) at (6.45,-4.02) {\textbf{Trace event}\\AND over tests in a word\\OR over forbidden words\\Survival at all visited sites};
\node[box] (depth) at (6.45,-5.98) {\textbf{Substitute at every input}\\Two decoding layers below\\at most 20 event layers};
\draw[route](path)--(depth);\draw[route](or.east)-|(3.23,-5.98)--(depth.west);
\node[box] (compare) at (6.45,-7.88) {\textbf{Compare probabilities}\\CRT and marginal correction\\then bounded independence};
\node[box] (back) at (0,-7.88) {\textbf{Return to the row average}\\Trace moment, then compression\\$\|\mathsf E(\sum_d\mathsf A_d)\mathsf E\|_{\rm op}$};
\draw[route](depth)--(compare);\draw[route](compare)--(back);
\end{tikzpicture}
\caption{From a step of size $qbd$ to a row graph and a bit circuit.
The example uses $q=11$, $r=1$, $bd=5$. Three bits illustrate the
decoder alone, with $*$ denoting either bit. Equation~\eqref{decode}
sets the precision in the proof.}
\label{fig:bridge}
\end{figure}

\paragraph{Returning to the row average.}
For the example in Figure~\ref{fig:bridge}, $12=1+11\cdot1$ and
$67=1+11\cdot6$. The allowed words $011$, $100$, $101$ give the
two AND terms shown. For the actual row law, any
$t_0:=\lceil L^{C_1}\rceil$ bits involve at most $t_0$ primes.
The Chinese remainder theorem (CRT) combines their moduli into a
product at most $e^{t_0L}$. Counting complete periods in the row
interval gives marginal error at most $\exp(2t_0L-L^A/2)$.
For clarity, let $f$ be the density of the actual bit law
relative to uniform measure and $\Delta$ the preceding marginal bound.
Each nonconstant Walsh coefficient of degree at most $t_0$ has
modulus at most $2\Delta$. Their sum in absolute value is at most
$2\Delta(t_0+1)n_{\rm bit}^{t_0}\le a:=e^{-L^{11}}$, since
$n_{\rm bit}\le e^{2L}$ and $A>C_1+20$. If $H$ is the corresponding
nonconstant low-degree part of $f$, then $(f-H+a)/(1+a)$ is
nonnegative, has mean one and has all those coefficients zero.
Walsh inversion on each marginal gives exact $t_0$-wise uniformity,
at total variation cost at most $3a/2$ since $\mathbb E|1-f|\le2$.
This is the correction in~\cite[Lemma 3.1]{graph}.
Braverman's comparison~\cite[Corollary 2]{brav} now applies
with the budget verified in Section~\ref{explicit-exponent}.
Each law incurs at most $2e^{2L}2^{-B_0}$ decoding error over
all primes, regardless of repeated visits. Thus the event error is
at most $e^{-L^{10}}$. The total absolute coefficient mass is at most
\[
 M|\mathcal D|^2(2e^{101L})^{2k}
 \exp(O(kL\log L))\,2^{2kJ}(L4^{100\log L})^{2k}
 \le\exp(O(L^5)).
\]
Here the factors count the external indices, signed numerical words,
exact padding states at all departures, indicator expansions and
remaining scalar bounds, respectively, as in~\cite[(5.4)--(5.5)]{graph}.
This comparison precedes absolute values of word expectations and
costs at most $e^{-L^9}$. The coarse indicator count suffices here.

\subsection{Deletion and orientation of the edges}
Let $\mathcal P:=\bigcup_i\mathcal P_i$ and
$H=\lfloor100\log L\rfloor$. For a site $x$ write
$N(x)=\omega_{\mathcal Q}(x)$ and $P_H(x)=\mathbf1_{N(x)\le H}$.
Use $\mathsf P_H$ for the corresponding diagonal projection.
Write $\mathcal B$ for the squarefree products of primes in
$\mathcal Q$, including $1$, and $\mathcal B_H$ for those with
$\omega(b)\le H$. Define
\[
 \rho_j(x,d)=\frac{1}{\mathcal W(x)}
 \sum_{\substack{b\in\mathcal B,\ b\mid x\\ R_j\le bd<e^\eta R_j}}u(b),
 \qquad
 \rho_j^{H}(x,d)=\frac{1}{\mathcal W(x)}
 \sum_{\substack{b\in\mathcal B_H,\ b\mid x\\ R_j\le bd<e^\eta R_j}}u(b).
\]
In a residue environment, $b\mid x$ means that every prime
dividing $b$ has zero residue at the site. A simultaneous CRT
representative realizes all these tests, so the integer and residue
formulas agree. On a row this convention gives the same divisors as
$n=r+qm$ by~\eqref{row}. The first density is~\cite[(4.9)]{graph}.

\begin{lem}[Agreement on the retained vertices]\label{densitybridge}
For $d\in\mathcal D$ and an allowed bin $j$, the padding density in
the block trace instance of~\cite{graphcode}, specialized as below,
is $\rho_j^H(x,d)$. At every site
\[
 P_H(x)\rho_j(x,d)=P_H(x)\rho_j^H(x,d).
\]
In particular the two densities agree at both endpoints of every
edge retained in the correlation below.
\end{lem}
\begin{proof}
In the namespace \texttt{OAI.TwoPointCorrelations}, we use the declaration\par\nobreak\noindent
{\small\texttt{ModFiveThetaInput.eventually\_actual\_block\_trace}}\par\nobreak\noindent
in \texttt{ActualBlockTrace.lean}~\cite{graphcode}.
Take $h=1$, the excluded prime set empty, $W=W_0$ and the
eligibility predicate $(d,b)\in\mathcal S_j$. This implies
\texttt{PaddingPairEligible}: the degree is at most $H$ and
$\lfloor\log(db)/\eta\rfloor=j$ belongs to the specified index set.
The prime supplies agree by the endpoint choice in Section~1,
with Lean index $i-1$ for slot $i$. In particular the padding primes
are precisely the primes not congruent to $1$ modulo $5$ at most $e^L$.

The instance passes \texttt{boundedPaddingDivisors} to
\texttt{maskedSignedIntegerWeight}. The former filters subset
products by the cardinality of their prime factor set, giving
exactly $\mathcal B_H$ by unique factorization. Unfolding
\texttt{canonicalTraceFamily} and \texttt{primeFamilyPairs},
the additional pair test on $\mathcal D\times\mathcal B_H$ is just
the bin condition. In either orientation the weight uses
\texttt{directedIntegerEdge}, whose two \texttt{integerEdgeKeep}
tests call \texttt{paddingDensity}. The two weight definitions give
\begin{align*}\texttt{actualPaddingCoefficient}(b)&=4^{\omega(b)},\\
\texttt{actualPaddingVertex}(\mathcal Q,x)^2&=5^{N(x)}=\mathcal W(x).\end{align*}
Thus the denominator is unchanged and the numerator is the
second sum above. If $P_H(x)=1$, every $b\in\mathcal B$ dividing
$x$ satisfies $\omega(b)\le N(x)\le H$. The two summation sets
then coincide. If $P_H(x)=0$, both masked quantities vanish.
\end{proof}

\paragraph{Why the additional projection is needed.}
The unmasked identity fails even under the original vertex bound
$N(x)\le400\log L$. For large $L$ choose $H+1$ different padding
primes at most $L$ (available by the prime number theorem modulo
five), and let $x$ be their product. For any $d\in\mathcal D$,
$\log(dx)\le 2L+(H+1)\log L<100L$, so its bin is allowed.
The term $b=x$ contributes $(4/5)^{H+1}>0$ to the difference
$\rho_j(x,d)-\rho_j^H(x,d)$, and no other term is negative.

\paragraph{The two graph conventions.}
Let $\tau_j(x,d)$ impose the original conditions
$N(x)\le400\log L$, $\rho_j(x,d)\le K/L$ and survival of the
forbidden-path deletion~\cite[Definition 5.1]{graph}.
Keep $\mathsf A_d,\mathsf H$ and $\mathsf E$ of
Proposition~\ref{transfer} unchanged throughout the moment proof.
In particular $\mathsf E$ retains $\omega_{\mathcal P}(x)\le6W_0J$.
For comparison, let $\mathsf A_d^H$ replace only $\rho_j$ by
$\rho_j^H$ in the two endpoint tests of $\mathsf A_d$, leaving the
edge set, forbidden words and all other weights fixed. By
Lemma~\ref{densitybridge}, entry by entry,
\[
 \mathsf P_H\mathsf E\Big(\sum_d\mathsf A_d^H\Big)\mathsf E\mathsf P_H
 =
 \mathsf P_H\mathsf E\Big(\sum_d\mathsf A_d\Big)\mathsf E\mathsf P_H .
\]
The right side has norm at most that in~\eqref{norm} on good rows
by contractivity of orthogonal projection. We make no comparison
of the uncompressed signed norms. The additional projection is applied to
the test vectors only after the moment estimate. The identity
concerns the density convention and does not assert formal
verification of our estimates.

Apply $\tau_j$, $\mathsf E$ and $P_H$ at both ends of each edge to
obtain $C_j^\circ$. We claim the following deletion bound,
using the nonnegative majorants of~\cite[proof of Lemma 4.6]{graph}
with a stronger degree tail:

\begin{equation}\label{delete}
 \sum_j|C_j-C_j^\circ|\ll SV_*
 \left[2^J(K^{-1}+L^{-100}+e^{-2W_0J})+e^{-L^{0.9}}\right].
\end{equation}
Indeed, first bound both function values by one and majorize the
centered product by $A_d^+=\prod_{p\mid d}(\mathbf1_{p\mid n}+1/p)$.
In the product law the two origins differ by $bd$. Translation
preserves that law and the tests for $b$ and $d$, so each endpoint
costs the same after the union bound. We have $\mathbb E A_d^+=2^J/d$.
For a fixed $d$ the bins are disjoint in $b$, so summing
the padding weights over all bins at a failing site gives at most
$\mathcal W(x)\mathbf1_{N(x)>H}$. Under the law tilted by
$\mathcal W/S$ the padding coordinates are independent with success
probabilities $5/(p+4)$, of sum at most $4\log L$ for large $L$
by partial summation in~\cite[(2.2)]{graph}. Since $N$ is integral,
\[
 \mathbb P^*(N>H)\le L^{-200}\mathbb E^* e^{2N}
 \le L^{-200+4(e^2-1)}\le L^{-100}.
\]
Thus the stronger cutoff, which subsumes the old degree cutoff,
costs at most $2^JSV_*L^{-100}$ per endpoint over all bins.
On $N\le H$ we may use the full density by
Lemma~\ref{densitybridge}.
By~\cite[Lemma 4.5]{graph},
$\mathbb E^*\sum_j\rho_j^2\ll1/L$, so the excess-density cost
is at most $(L/K)\mathbb E^*\sum_j\rho_j^2\ll1/K$.
Under the separate tilt by $A_d^+/\mathbb E A_d^+$, at most $J$
selected primes are forced into the degree upper bound, and the
others have total mean at most $2W_0J$. Thus the slot-degree tail
is at most $\exp(-6W_0J+J+2(e-1)W_0J)\le e^{-2W_0J}$.
For the forbidden sites~\cite[Lemma 5.3]{graph} gives probability
at most $\exp(-L^{.995}/2)$. The total absolute row weight per bin
is bounded by $\mathcal W\prod_i(\omega_{\mathcal P_i}+V_i)$,
whose second moment is at most
$\prod_{p\in\mathcal Q}(1+24/p)\prod_i(4V_i^2+V_i)=L^{O(1)}$
by independence. Cauchy--Schwarz still gives the last error
in~\eqref{delete} after summing the bins.

For the integer comparison use $1\le n\le T_j$, with origins
$nq^{-1}$ and $nq^{-1}+bd$ coordinatewise. A target residue $t$
becomes $qt$ or $q(t-bd)$ modulo $p$. Test excess density only
after the low padding degree test passes, enumerating exact states
as above. Each degree failure is a union over subsets of the
threshold size rounded up to the first forbidden integer.
With both endpoints, at most $e^{101L}$ pairs across all bins,
$2^J$ terms per $A_d^+$ and $u(b)\le4^{100\log L}$,
the total coefficient mass is $\le\exp(O(L^4))$ even with
$\exp(O(L\log L))$ state choices. These events have depth at most
20 and size at most $e^{L^6}$ by the construction in
\cite[proof of Lemma 4.6]{graph}. Since $\lfloor T_j\rfloor\ge q$,
the total comparison error is $\le e^{-L^9}$ and changing the
normalization to $T_j$ costs $O(q^{-1}\exp(O(L^4)))$.

The equality of the two restricted densities is a mathematical
identification of the definitions in~\cite{graphcode}.
The scope statement for the final Lean results does not certify
our constants or this additional projection. A permitted axiom
list does not determine the actual dependencies of a declaration.

For an increasing edge with $n':=n+qbd$ the matrix entry is
\begin{equation}
 \mathsf A_d(m,m+bd):=
 \frac{Lu(b)\mathbf1_{b\mid n}\tau_j(n,d)\tau_j(n',d)}
 {\sqrt{\mathcal W(n)\mathcal W(n')}} A_d(n).
\end{equation}
If $n\le T_j$ then $T_j<n'\le3T_j$ for large $q$. Both positions
lie in the block since $m+bd\le3R_j$. Restrict the row vector with
entries $\sqrt{\mathcal W(n)}f_c(n)P_H(n)$
to $[1,T_j]$ and $(T_j,3T_j]$ respectively, obtaining $U_r,V_r$.
Both vectors lie in the range of $\mathsf P_H$. The disjoint
supports select exactly one orientation, giving
\begin{equation}
 \label{oriented}LT_j C_j^\circ=\sum_{r=1}^q
 V_r^*\mathsf E\left(\sum_d\mathsf A_d\right)\mathsf E U_r .
\end{equation}
By the compression identity above, $\mathsf A_d^H$ gives
exactly the same right side. In particular this identity retains
the imaginary part. The sum of
the squared vector norms is at most
$\sum_{n\le3T_j}\mathcal W(n)\le3T_jS$. Use Cauchy--Schwarz and
\eqref{norm} on good rows. On each exceptional row the squared norms
are $O(R_j5^H)$, and, after projection,
$\sum_d|A_d(n)|\le\prod_i(\omega_{\mathcal P_i}(n)+V_i)\le(8W_0)^J$
by arithmetic--geometric mean. Thus the weighted row sums~\cite[(8.4)--(8.5)]{graph}
bound the operator norm by $2K(8W_0)^J$. Their normalized contribution
is $O(e^{-2k}L^{O_{W_0}(1)})$. Hence
\begin{equation}\label{bin}
 |C_j^\circ|\ll SK(C_3\sqrt{W_0})^J/L+e^{-L}.
\end{equation}

\subsection{Return to the original sum}
Sum~\eqref{bin} over $O(L/\eta)$ bins and use~\eqref{delete}
and~\eqref{recovery}. Dividing by $S_0\ge SV_*/2$ cancels the padding
mass. The reciprocal prime estimate~\cite[(2.3)]{graph} gives
$V_i=1.5W_0+o(1)$ uniformly, hence $V_*\ge(1.49W_0)^J$.
Taking the maximum over $c$ gives
\begin{align}
 R_q\ll{}&\eta+q^{-1}+2^J\eta^{-1}L^{-1/20}
 +2^J(K^{-1}+L^{-100}+e^{-2W_0J})\\
 &+\frac K\eta\left(\frac{C_3}{1.49\sqrt{W_0}}\right)^J
 +e^{-L^{0.9}}.\label{final}
\end{align}
\section{Explicit exponent}\label{explicit-exponent}

\subsection{Independence budget}
By~\eqref{depth}, use the depth bound $22$, size bound $\exp(2L^6)$
and target error $\exp(-L^{11})$. For depth $d$, size $m$ and error $\epsilon$,
Braverman~\cite[Corollary 2]{brav} gives the sufficient order
\[
 \left\lceil 3\cdot60^{d+3}(\log m)^{(d+1)(d+3)}
 (5\log(15m/\epsilon))^{d(d+3)}\right\rceil .
\]
Our parameters bound this by \begin{equation}
 O\!\left(L^{6\cdot23\cdot25+11\cdot22\cdot25}\right)=O(L^{9500}).
\end{equation} Thus $t_0=\lceil L^{9501}\rceil$ suffices for large $L$, and
$A=9600>9501+20$ as required in Section~\ref{bridge}.

\subsection{An explicit moment bound}\label{traceproof}
Fix $W_0=600000$ before taking $L$ sufficiently large. Thus
$k=\lfloor L\rfloor$, $J=\lfloor(\log L)/(1200W_0)\rfloor\to\infty$.
All estimates here are uniform in the bin. We use the intermediate
estimates in the proof of~\cite[Theorem 5.4]{graph}. Its unspecified
constant alone would not give the following bound.

\begin{lem}\label{moment}
In the product model of Proposition~\ref{transfer}, before
applying $\mathsf P_H$, with
$\mathsf H_{d,d'}=\mathbf1_{d\ne d'}\mathsf A_{d'}$, we have
\[
 \mathbb E\|\mathsf H^k\|_{\rm HS}^2
 \le K^{2k}(8W_0)^{Jk}\exp(o(Jk))+o(1).
\]
The Hilbert--Schmidt norm uses counting measure.
\end{lem}
\begin{proof}
\par\smallskip\noindent\emph{The word and its designations.}
Expanding the square joins two paths with common endpoints, reversing
the second by symmetry. Each half of the resulting closed word has
unequal consecutive whole tuples. There is no such requirement across
the joins. At step $a$ the signed displacement is
$D_a=\epsilon_a b_a d_a$, where $(d_a,b_a)\in\mathcal S_j$.
Given the word and the start, all sites are determined. The initial
site and external copy indices cost at most
$M|\mathcal D|^2\le\exp(107L+O(1))$, $M=\lceil e^{103L}\rceil$,
by~\cite[(5.4)]{graph}. Each closed-word visit contributes one denominator
$\mathcal W$ after pairing the two square roots around the closed word.

For each column record the partition of the $2k$ positions into equal
prime labels, numbering classes by first occurrence. Different columns
have disjoint prime supplies. Let $S_1$ count the singleton classes
over all columns. As in~\cite[Lemma 5.5, (5.6)--(5.8)]{graph}, keep
singleton factors centered. For a uniform residue $Z$ modulo $p$,
\[
 \mathbb E[(\mathbf1_{Z=a}-1/p)F(Z)]
       =p^{-1}\mathbb E[F(a)-F(Z)] .
\]
Apply this identity in each singleton coordinate before taking
absolute values. The resulting mixed difference of the survival
indicator has modulus at most $2^{S_1}$. The other cuts and weights
use only padding residues and numerical data, since neither $\mathsf E$ nor $\mathsf P_H$ is
inserted in $\mathsf H$. Thus singleton positions are determined by
the partitions and carry no separate binary designation.

At every occurrence of a nonsingleton choose the divisibility
indicator (lit) or the scalar $-1/p$ (unlit). Let $U$ count the unlit
occurrences. All lit departures for one prime must agree modulo that
prime or the contribution vanishes. When they agree they force one
residue, giving a single factor $1/p$. Each unlit occurrence gives a
further $1/p$ in absolute value. Even a wholly unlit class supplies
at least one reciprocal. These are exactly the nonnegative majorants
of~\cite[(5.8)]{graph}.

\par\smallskip\noindent\emph{Exceptional terms, before sharpening the count.}
Write $r_0=\lfloor L^{1/50}\rfloor$. For a column with successive
labels $z_a$ and coordinate vectors $e_z$, put
$v(i)=\sum_{a<i}(D_a/p_{z_a})e_{z_a}$. A high-rank column has $r_0$
pairs $(e_z,v(i)-v(i'))$ from lit occurrences of the same label
whose $2r_0$ vectors are jointly independent over $\mathbb R$.
We invoke~\cite[Lemmas 5.6, 6.2 and 6.5]{graph} on the full
majorants. The union of $U>L^{1/50}$, a high-rank column, and
$S_1>L^{1/4}$ costs at most
\[
 e^{-L^{1+1/200}}+O(e^{-c_0 L^{203/200}})+e^{-L^{21/20}}=o(1)
\]
for an absolute $c_0>0$, including the external indices.

Here are the hypotheses behind these invocations. In the rank
argument~\cite[Lemmas 6.1--6.2]{graph}, $D_a/p_{z_a}$ depends
only on the sign, padding and other columns. After removing the
controlling columns from the difference matrix, joint independence
gives an invertible $r_0$-column minor. Dropping distinctness in the
positive reciprocal sum gives independent draws of mass $1/(pV_i)$
in column $i$, with maximum at most $e^{-L^{.995}}$.
The difference vector after multiplication by that minor has entries
bounded by $2k e^{103L+1}$, using $b_a\le e^{100L+1}$ and the
other-column product bound $e^{2L}$. For the singleton argument
we use exactly the minimal prohibited words of~\cite[Definition 5.1]{graph}
of length at most $\lfloor L^{1/10}\rfloor$. A nonzero mixed difference
with $S_1>L^{1/4}$ therefore falls under the common-witness and
active-label lemmas~\cite[Lemmas 6.3--6.4]{graph} used in Lemma 6.5
there. The words, residue draws and their translations are those of
the product model with $h=\ell=1$. Neither the arithmetic twist nor
the sampled row occurs in these external estimates.

\par\smallskip\noindent\emph{A uniform code for the remaining patterns.}
We refine the count in~\cite[Lemmas 7.1--7.2]{graph}.
Only lit-consistent terms with nonzero integrand need be encoded.
Some hybrid in the mixed difference then survives, and the padding
tests hold. All but at most $S_1+U$ positions are perfect, meaning
that all their slots are lit nonsingletons. Split perfect stretches
within each half into blocks of length $\lfloor L^{1/10}\rfloor$
with a possible shorter last block. There are
$B\ll 1+k/L^{1/10}+S_1+U$ blocks. They are positive paths through
surviving vertices, so Lemma 7.1 there gives one run per label
when present in a block and nonzero displacement on every nonempty
subinterval.

In the quotient construction of Lemma 7.2 there, fewer than $2r_0$
labels per column are omitted because the column is not high-rank.
Cutting at their runs and block boundaries leaves
$O((2r_0+1)B)=O(L^{.92})$ regular segments and $O(L^{.92})$
omitted runs. The incidence forest has at most $4k$ vertices.
Each segment traces a simple path from line to line, possibly a
single vertex. Every edge comes from a transition on such a path.
Every leaf is therefore a path endpoint, and each isolated line is
represented by a one-run segment. The degree sum in each tree bounds
the number of branching vertices by the number of leaves.
There are also at most as many components as segments.

Root each component at a line and order the trees and children.
Vertex types alternate from each root. In preorder all but
$O(L^{.92})$ vertices have one child. Encoding the total length,
root positions, exceptional positions and their child counts takes
$O(L^{.92}\log(4k))=o(k)$ bits. These counts reconstruct the ordered
forest. Record the ordered pair of line indices for each segment.
The unique connecting path determines its ordered run labels.
Record also the imperfect positions and representatives of their
labels, the block boundaries, the omitted run indices and their
equality partition. Each list has $O(L^{.92})$ entries of
$O(\log(4k))$ bits. Omitted and regular labels are disjoint.
At most $2k$ further bits specify all run boundaries. This decodes
the entire partition, without knowing numerical primes or paddings.
The union over all coefficients thus costs at most $2^{2k+o(k)}$
per column, including the forest itself.

\par\smallskip\noindent\emph{Counting designations after deletion.}
Only now use $U\le L^{1/50}$. For fixed partitions the set of
unlit nonsingleton positions determines every remaining choice,
since its complement among nonsingletons is lit. Allowing this set
to range even over all $2kJ$ positions gives the upper bound
\[
 N_{\rm des}\le\sum_{v=0}^{\lfloor L^{1/50}\rfloor}\binom{2kJ}{v}
 \le (1+L^{1/50})(2kJ)^{L^{1/50}}=\exp(o(Jk)).
\]
Indeed its logarithm is $O(L^{1/50}\log(2kJ))$. In particular
the coarse $2^{2kJ}$ of~\cite[Section 7.4]{graph} is replaced here.
The singleton difference has already paid for all its subsets.
No hybrid or choice of a witnessing forest is summed over:
the code bounds the set of partitions and the hybrid was used only
to prove existence of a code.

\par\smallskip\noindent\emph{Summing the weights.}
Keep one reciprocal per distinct class and bound the mixed difference
by $2^{S_1}$. Fix a pattern, its numerical labels, directions,
designations and the non-slot residue environment. Drop closure,
block restrictions and arrival cuts only after pairing denominators.
For any current site $x$ and fixed tuple $d$, the remaining
departure weights satisfy
\[
 \sum_{b:(d,b)\in\mathcal S_j}
 \frac{Lu(b)\mathbf1_{b\mid x}}{\mathcal W(x)}
 \mathbf1_{\rho_j(x,d)\le K/L}
 \le L\rho_j(x,d)\mathbf1_{\rho_j(x,d)\le K/L}\le K .
\]
For a backward step divisibility by $b$ agrees at both ends.
Induction from the last step, uniformly in its starting site, gives
$K^{2k}$ by~\cite[Lemma 7.3]{graph}. This bound survives averaging
over that environment. The code universe was independent of the
padding, so the enlargement to all padding sequences is legitimate.
If $m_i$ counts distinct labels in column $i$, then
$\sum_i m_i\le Jk+S_1/2$. Relaxing numerical distinctness now gives
$\prod_i V_i^{m_i}\le(2W_0)^{Jk+L^{1/4}/2}$, without any permutation
factor. The $2^{2k}$ directions determine the signs of all steps.
Together with the fixed start and copies these data determine both
paths whenever admissible.

Consequently the remaining contribution is bounded by
\begin{align*}
 &M|\mathcal D|^2\,2^{2k}\,2^{L^{1/4}}\,
   2^{2Jk+o(Jk)}\,N_{\rm des}\,K^{2k}
   (2W_0)^{Jk+L^{1/4}/2}\\
 &\hspace{20mm}{}\le K^{2k}(8W_0)^{Jk}\exp(o(Jk)).
\end{align*}
Indeed $O(L)+O(k)+O(L^{1/4}\log(2W_0))=o(Jk)$ for fixed $W_0$.
Only the run bits and the main reciprocal mass contribute the
base $4\cdot 2W_0$ beside the padding factor. Adding the exceptional
contribution proves the lemma.
\end{proof}

\subsection{Compression and the final exponent}\label{compress}
By Section~\ref{bridge} the squared moment averaged over rows is
at most the bound of Lemma~\ref{moment} plus $e^{-L^9}$.
Since $2.83^2=8.0089>8$, the ratio of its main upper bound to
$[K(2.83\sqrt{W_0})^J]^{2k}$ tends to zero. The two additive
errors also have vanishing ratio. This proves the row moment
bound with $C_2=2.83$ for sufficiently large $L$.

Since $\rho(\mathsf H)^{2k}\le\|\mathsf H^k\|_{\rm HS}^2$,
Markov's inequality gives $\rho(\mathsf H)\le eK(C_2\sqrt{W_0})^J$
outside a fraction $e^{-2k}$ of the rows. The matrices are symmetric
and $\mathsf E$ is an orthogonal projection. By~\cite[Lemma 8.2]{graph}
the individual norms are at most $2K$ and the square sum on its
range is bounded by $4K^2(8W_0)^J$ times the squared vector norm.
Thus~\cite[Lemma 8.1]{graph} bounds the compressed norm by
\[
 3K\max\{2,2(8W_0)^{J/2},e(C_2\sqrt{W_0})^J\}
 \le K(2.84\sqrt{W_0})^J .
\]
The last inequality holds eventually because
$\sqrt8<2.83<2.84$ and $J\to\infty$. This repeats the transfer
in~\cite[Proposition 8.3]{graph} with an eventual constant and
finishes the proof of Proposition~\ref{transfer}.

Finally $e^{12}(2.84/1.49)^2<591287<600000$
(for example $e<2.718282$ by the exponential series).
Thus $K/\eta=e^{5J}$ leaves at most $e^{-J}$ in the spectral term
of~\eqref{final}. After division by $e^{-J}$ the recovery error
$2^J\eta^{-1}L^{-1/20}$ is
$e^{(2+\log 2)J}L^{-1/20}=o(1)$ since $J\le\log L/(1200W_0)$.
The three deletion terms after the same division are
\[
 e^{(\log 2-3)J},\qquad e^{(1+\log 2)J}L^{-100},\qquad
 e^{(1+\log 2-2W_0)J},
\]
all tending to zero. Also $(L/\eta)e^{-L}\ll e^{-L^{.9}}$
and $q^{-1}+e^{-L^{.9}}=o(e^{-J})$. Since $\eta=e^{-J}$,
\[
 R_q\ll e^{-J}\le eL^{-1/(1200W_0)}\le e(\log q)^{-\gamma},\qquad
 \gamma=\frac1{1200AW_0}=\frac1{6\,912\,000\,000\,000}.
\]
Equation~\eqref{cutoff} proves Theorem~\ref{main} for large $q$.
For each of the finitely many smaller primes, take primes
$p\equiv a$ and $p'\equiv1\pmod q$ by Dirichlet's theorem.
Then $p$ and $pp'$ give both signs, so enlarging the constant suffices.

\section{Numerical illustration}
Figure~\ref{fig:forest} shows an incidence tree of the type used in the trace estimate. Circles are line vertices, squares are transition points, and the blue path is one regular segment. For example, take three lines in $\mathbb R^4$ given by $\ell_1:=\{(t,0,0,0)\}$, $\ell_2:=\{(0,t,0,0)\}$, and $\ell_3:=\{(0,2,t,0)\}$ for real $t$, with transition points $(0,0,0,0)$ and $(0,2,0,0)$. The regular segment from $\ell_1$ to $\ell_3$ recovers three run labels. The branch represents another line through the second transition point in the fourth coordinate direction.
\begin{figure}[ht]
\centering
\begin{tikzpicture}[line/.style={circle,draw,minimum size=8mm},pt/.style={rectangle,draw,inner sep=4pt}]
\node[line](a) at (0,0) {$\ell_1$};
\node[pt](p) at (1.4,0) {$p_1$};
\node[line](b) at (2.8,0) {$\ell_2$};
\node[pt](r) at (4.2,0) {$p_2$};
\node[line](c) at (5.6,0) {$\ell_3$};
\node[line](d) at (4.2,-1.1) {$\ell_4$};
\draw[blue,thick](a)--(p)--(b)--(r)--(c);
\draw(r)--(d);
\end{tikzpicture}
\caption{A regular segment and a branch in the incidence forest.}
\label{fig:forest}
\end{figure}

The normalized saving factor is $(\log q)^{-\gamma}=e^{-x}$ with $x:=\gamma\log\log q$. At $x=1$ this factor is approximately $0.3678794412$ and $\log\log q=6\,912\,000\,000\,000$. Figure~\ref{fig:saving} uses the scaled variable $x$ because the corresponding moduli are enormous. The curve represents the analytic factor in the bound. The implied constant and the starting modulus are unspecified.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=0.67cm,y=3cm]
\draw[->](0,0)--(10.7,0) node[right]{$x$};
\draw[->](0,0)--(0,1.12) node[above]{$e^{-x}$};
\foreach \x in {0,2,4,6,8,10}
  \draw (\x,0)--++(0,-.03) node[below]{\small \x};
\foreach \y in {0.25,0.5,0.75,1}
  \draw (0,\y)--++(-.12,0) node[left]{\small \y};
\draw[blue,thick,domain=0:10,samples=101] plot (\x,{exp(-\x)});
\fill[blue] (1,{exp(-1)}) circle[radius=1.6pt];
\end{tikzpicture}
\caption{The logarithmic saving factor as a function of $x=\gamma\log\log q$.}
\label{fig:saving}
\end{figure}

The following Python code reproduces the parameter calculation and samples the curve.
\begin{verbatim}
from decimal import Decimal as D, getcontext
from fractions import Fraction

getcontext().prec = 50
depth = 22
power = 6*(depth+1)*(depth+3) + 11*depth*(depth+3)
A, W0 = 9600, 600_000
C3, v = D("2.84"), D("1.49")
threshold = D(12).exp() * (C3/v)**2
gamma = Fraction(1, 1200*A*W0)
print(power, threshold, gamma)
for x in (0, 1, 2, 4, 6, 10):
    print(x, (-D(x)).exp())
\end{verbatim}
\section{AI declaration}\label{ai-declaration}

This work reports conclusions produced using Codex GPT6.3 astra in
persistent mode, at an API cost of US\$30 as reported by the author. The
author is interested in the problem and does not fully understand the
paper or its proof. Section~\ref{leancitations} describes the scope of the Lean verification.
The author offers this work as a starting point for
others to scrutinize and build on.

\clearpage
\section{Lean verification and external inputs}\label{leancitations}

The Lean source code and axiom audit are available at\par
\noindent\url{https://github.com/maradona20200204/Liouville_BreakingSquareBarrier}.

We have verified in Lean the existence of a positive logarithmic
saving in Theorem~\ref{main}, using analytic consequences of RH and
Dirichlet GRH and Lean results from OpenAI's \emph{Ordinary two-point
correlations of multiplicative functions}~\cite{graph,graphcode}.
The local proof also assumes the modulus-five estimate in item~3
below. More precisely, \texttt{LiouvilleAP.solution} in
\texttt{Solution.lean} proves \texttt{LiouvilleAP.LogSaving}, which
asserts that there exist $\gamma,C>0$ and $Q\in\mathbb N$ such that
for every prime $q\ge Q$, every $a\in(\mathbb Z/q\mathbb Z)^\times$
and each $\sigma\in\{-1,1\}$ there is an integer $n$ with
\[
  1\le n\le Cq^2(\log q)^{-\gamma},\qquad
  n\equiv a\pmod q,\qquad \lambda(n)=\sigma .
\]
\noindent\textbf{No \texttt{sorry} and no \texttt{native\_decide}.}
Neither construct occurs in our local Lean proof sources.
The transitive axiom report for the final theorem contains neither
\texttt{sorryAx} nor any axiom for native evaluation.
The three analytic assumptions are explicit and are stated below.

The Lean argument chooses the amplification parameters after obtaining
the spectral constant. The specific exponent in (4) requires the
sharper counts in Section~\ref{explicit-exponent} and remains a
paper result.

\subsection{Axioms of the local proof}
The output of \texttt{\#print axioms LiouvilleAP.solution} in
\texttt{AxiomAudit.lean} records exactly six dependencies, listed
below. There is no \texttt{sorryAx}. The first three names have the
prefix \texttt{LiouvilleAP.External.} The links point to the proof
files at OpenAI revision \texttt{25d68c071b48}. For items 1 and 2
they identify the underlying zero theorems. The deductions from
those theorems to the displayed estimates are outside our Lean build.

\begin{enumerate}
\item \texttt{grhPrime} (\texttt{GRH.lean}).
There exists an absolute $C>0$ such that for every integer $m\ge1$,
every nonprincipal Dirichlet character $\chi\bmod m$ and every
integer $x\ge2$,
\[
 \left|\sum_{p\le x}\chi(p)\right|
 \le C\sqrt{x}\,\bigl(\log(2mx)\bigr)^2 .
\]
Here and below $p$ runs over primes. The same $C$ works for induced
characters and for varying moduli. The upstream input is
\href{https://github.com/openai/math/blob/25d68c071b4859f800ddbe07a3d51f37830104d2/lean/OAI/NumberTheory/ExtendedRiemannHypothesis/FormalConjectures.lean#L179}{\texttt{GRH.generalized\_riemann\_hypothesis}
(FormalConjectures.lean, line 179)} in OpenAI Math 384~\cite{erh,lean},
under the namespace \texttt{OAI.NumberTheory}. It locates the
nontrivial zeros for primitive characters. The explicit formula,
removal of prime powers and partial summation give the estimate
for primitive nonprincipal characters. Inducing to modulus $m$
removes at most $\log m/\log 2$ primes. See Lemma~\ref{major}
and~\cite{explicit}.

\item \texttt{rhSign} (\texttt{GRH.lean}).
For every $\varepsilon>0$ there exists $C_\varepsilon>0$ such that
for every integer $x\ge1$,
\[
 \left|\sum_{1\le n\le x}\lambda(n)\right|
       \le C_\varepsilon x^{1/2+\varepsilon}.
\]
The upstream input is OpenAI Math 384,
\href{https://github.com/openai/math/blob/25d68c071b4859f800ddbe07a3d51f37830104d2/lean/OAI/NumberTheory/ExtendedRiemannHypothesis/Main.lean#L24}{\texttt{riemannHypothesis}
(Main.lean, line 24)} in
\texttt{OAI.NumberTheory.ExtendedRiemannHypothesis}.
Indeed, the classical RH bound for the Mertens function
$M(y)=\sum_{b\le y}\mu(b)$ gives
\[
 \left|\sum_{a\le\sqrt x}M(x/a^2)\right|
 \ll_\varepsilon x^{1/2+\varepsilon}
           \sum_{a\ge1}a^{-1-2\varepsilon}.
\]
The sum inside the absolute value is the Liouville sum by
$\lambda(n)=\sum_{a^2b=n}\mu(b)$. This is the untwisted input for
the principal component.

\item \texttt{modFiveThetaInput} (\texttt{ModFive007.lean}).
Let $\mathcal P_1$ consist of primes congruent to $1\bmod 5$
and $\mathcal P_0$ of all other primes, including $5$. Set
$\delta_1=1/4$ and $\delta_0=3/4$. There exist $c>0$ and $C\ge0$
such that for both $i\in\{0,1\}$ and every real $x\ge2$,
\[
 \left|\sum_{\substack{p\le x\\p\in\mathcal P_i}}\log p
            -\delta_i x\right|
 \le Cx\exp\bigl(-c\sqrt{\log x}\bigr).
\]
This is exactly the
\href{https://github.com/openai/math/blob/25d68c071b4859f800ddbe07a3d51f37830104d2/lean/OAI/NumberTheory/TwoPoint/Fourier/ModFivePrimes.lean#L47}{\texttt{ModFiveThetaInput} proposition}
proved by
\href{https://github.com/openai/math/blob/25d68c071b4859f800ddbe07a3d51f37830104d2/lean/OAI/NumberTheory/TwoPoint/Fourier/ModFivePrimeNumberTheorem.lean#L116}{\texttt{modFiveThetaInput}
(ModFivePrimeNumberTheorem.lean, line 116)}
in \texttt{OAI.TwoPointCorrelations} of OpenAI Math 007.
The local project imports the definition and assumes its proof.

\item \texttt{propext} (propositional extensionality).
For $P,Q:\mathrm{Prop}$, $(P\leftrightarrow Q)\to P=Q$.
\item \texttt{Classical.choice}. For any type $\alpha$,
$\mathrm{Nonempty}(\alpha)\to\alpha$. This selects an element
given a proof of nonemptiness.
\item \texttt{Quot.sound}. For a relation $r$ on $\alpha$ and
$a,b\in\alpha$,
$r(a,b)\to \mathrm{Quot.mk}\,r\,a=\mathrm{Quot.mk}\,r\,b$.
\end{enumerate}
Items 4--6 belong to Lean's foundations. They have no separate
OpenAI proof location. The
\href{https://github.com/openai/math/blob/25d68c071b4859f800ddbe07a3d51f37830104d2/lean/ComparatorChallenges/ExtendedRiemannHypothesis.json}{comparator configuration for Math 384}
lists them as permitted axioms. Our list above comes from the
local theorem's actual dependencies.

\subsection{External verification and the author's assessment}
Limited computing resources prevented the author from rebuilding
all upstream proof dependencies locally. Levent Alp\"oge announced
a proof of RH and Dirichlet GRH with Claude~\cite{alpoge}.
OpenAI independently reported a proof of the extended Riemann
hypothesis~\cite{erh,lean}. Rubinstein reports independent checks
of both developments, and Sutherland and collaborators report
checks of the later Alp\"oge et al. ERH project~\cite{rubchecks,suthchecks}.
These checks concern the upstream results. They do not test this
paper's reductions or its numerical constants.

On the strength of these independent results and checks, the
classical deductions in items 1 and 2, and the cited proofs of the
local graph estimates, the author believes the inputs to be correct
and regards the logarithmic saving as unconditional. We retain the
hypotheses in Theorem~\ref{main} to identify exactly what the paper
uses. The local Lean certificate proves the existence statement
relative to the six axioms above.

\subsection{Correspondence with OpenAI Math 007}

Table~\ref{leanmap} records the declarations from OpenAI Math 007
that we consult or compare with this argument. G denotes the paper
\cite{graph}. The proofs invoke its paper results. The code in
\cite{graphcode} determines the density compared in
Lemma~\ref{densitybridge}. A related declaration can have different
hypotheses or constants. The table distinguishes direct uses from comparisons.

{\raggedright Each link opens the declaration at revision \texttt{25d68c071b48}.
For the three final statements the namespace is
\texttt{OAI.OrdinaryTwoPointCorrelations}.
For all subsequent rows it is \texttt{OAI.TwoPointCorrelations}.
Locations refer to this paper. We list the cited interfaces and omit
their internal library dependencies.\par}

\begingroup
\footnotesize
\setlength{\tabcolsep}{3pt}
\setlength{\LTpre}{7pt}
\newcommand{\declgroup}[1]{\multicolumn{3}{@{}l}{\bfseries #1}\\*[-1pt]\midrule}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{.425\linewidth}>{\raggedright\arraybackslash}p{.128\linewidth}>{\raggedright\arraybackslash}p{.41\linewidth}@{}}
\caption{OpenAI Math 007 declarations and their role in this paper.}\label{leanmap}\\
\toprule
\textbf{Lean declaration} & \textbf{Location} & \textbf{Use or limitation}\\
\midrule
\endfirsthead
\multicolumn{3}{@{}l}{\textsc{Table \thetable.} OpenAI Math 007 declarations (continued)}\\
\toprule
\textbf{Lean declaration} & \textbf{Location} & \textbf{Use or limitation}\\
\midrule
\endhead
\bottomrule
\endfoot
\declgroup{Final statements and scope}
\href{https://github.com/openai/math/blob/25d68c071b4859f800ddbe07a3d51f37830104d2/lean/OAI/NumberTheory/TwoPointCorrelations/FinalMain.lean#L10}{\texttt{liouville\_\allowbreak{}log\_\allowbreak{}saving}} & \S2.1 & Fixed affine forms only. The implied constant may depend on the forms, so this cannot supply our moving shift.\\[4pt]
\href{https://github.com/openai/math/blob/25d68c071b4859f800ddbe07a3d51f37830104d2/lean/OAI/NumberTheory/TwoPointCorrelations/FinalMain.lean#L18}{\texttt{binary\_\allowbreak{}corrected\_\allowbreak{}elliott}}\par \href{https://github.com/openai/math/blob/25d68c071b4859f800ddbe07a3d51f37830104d2/lean/OAI/NumberTheory/TwoPointCorrelations/FinalMain.lean#L26}{\texttt{affine\_\allowbreak{}corrected\_\allowbreak{}elliott}} & \S2.1 & Neither Elliott limit is used. Neither supplies the quantitative uniform bound in (6).\\[4pt]
\declgroup{Prime supplies, Fourier estimates and recovery}
\href{https://github.com/openai/math/blob/25d68c071b4859f800ddbe07a3d51f37830104d2/lean/OAI/NumberTheory/TwoPoint/Fourier/ModFivePrimeNumberTheorem.lean#L116}{\texttt{modFiveThetaInput}} & \S\S4--5, 6.3 & G (2.2)--(2.3). Fixed-modulus prime input for the slot masses and the padding degree estimate in (28).\\[4pt]
\href{https://github.com/openai/math/blob/25d68c071b4859f800ddbe07a3d51f37830104d2/lean/OAI/NumberTheory/TwoPoint/Bounds/PrimeReciprocalTheorem.lean#L28}{\texttt{primeReciprocalInput}} & \S4 & Reciprocal prime input for the sieve estimates. The proof of (9) also uses the classical Mertens product estimate.\\[4pt]
\href{https://github.com/openai/math/blob/25d68c071b4859f800ddbe07a3d51f37830104d2/lean/OAI/NumberTheory/TwoPoint/Bounds/RoughFourierSieve.lean#L17}{\texttt{PrimeReciprocalInput.\allowbreak{}rough\_\allowbreak{}fourier}} & Lemma 4.2 & G 4.2 at $h=1$. The supremum and fourth moment bound the large-value set in (12). Our application takes integer $D=\min\mathcal Z$.\\[4pt]
\href{https://github.com/openai/math/blob/25d68c071b4859f800ddbe07a3d51f37830104d2/lean/OAI/NumberTheory/TwoPoint/Walks/CanonicalRetainedMass.lean#L14}{\texttt{ModFiveThetaInput.\allowbreak{}eventually\_\allowbreak{}canonical\_\allowbreak{}retained\_\allowbreak{}mass}} & \S5, (16)--(19) & G 2.2. The lower bound $S_0\ge SV_*/2$ permits division in \S~6.3. The upper bound follows by dropping restrictions.\\[4pt]
\declgroup{Sampling, deletion and the passage to rows}
\href{https://github.com/openai/math/blob/25d68c071b4859f800ddbe07a3d51f37830104d2/lean/OAI/NumberTheory/TwoPoint/Circuits/BravermanDepth22Theorem.lean#L11}{\texttt{bravermanDepth22Input}} & \S\S6.1, 7.1 & Depth-22 input. We compute the explicit order in (34) from Braverman's published Corollary 2.\\[4pt]
\href{https://github.com/openai/math/blob/25d68c071b4859f800ddbe07a3d51f37830104d2/lean/OAI/NumberTheory/TwoPoint/Bounds/EventualResidueComparison.lean#L13}{\texttt{BravermanDepth22Input.\allowbreak{}eventually\_\allowbreak{}residue\_\allowbreak{}comparison}}\par \href{https://github.com/openai/math/blob/25d68c071b4859f800ddbe07a3d51f37830104d2/lean/OAI/NumberTheory/TwoPoint/Bounds/EventualResidueComparison.lean#L86}{\texttt{BravermanDepth22Input.\allowbreak{}eventually\_\allowbreak{}scalar\_\allowbreak{}residue\_\allowbreak{}comparison}} & \S6.1, (25)--(27) & G 3.1 and 3.2. Compare one residue event, then a weighted sum. The existential scale in Lean does not specify $A=9600$.\\[4pt]
\href{https://github.com/openai/math/blob/25d68c071b4859f800ddbe07a3d51f37830104d2/lean/OAI/NumberTheory/TwoPoint/Bounds/PaddingBinSquare.lean#L104}{\texttt{ModFiveThetaInput.\allowbreak{}padding\_\allowbreak{}bin\_\allowbreak{}square}} & \S6.2, (28) & G 4.5. The sum of squared bin masses under the tilted law costs $O(1/L)$, uniformly in the logarithmic offset.\\[4pt]
\href{https://github.com/openai/math/blob/25d68c071b4859f800ddbe07a3d51f37830104d2/lean/OAI/NumberTheory/TwoPoint/Bounds/ActualProhibitedDensity.lean#L26}{\texttt{ModFiveThetaInput.\allowbreak{}eventually\_\allowbreak{}actual\_\allowbreak{}prohibited\_\allowbreak{}density}} & \S6.2, (28) & G 5.3. The probability of a forbidden starting site is at most $\exp(-L^{.995}/2)$.\\[4pt]
\href{https://github.com/openai/math/blob/25d68c071b4859f800ddbe07a3d51f37830104d2/lean/OAI/NumberTheory/TwoPoint/Walks/ProhibitedCircuitBounds.lean#L69}{\texttt{prohibitedCircuit\_\allowbreak{}size\_\allowbreak{}scale}} & \S\S6.1--6.2 & Circuit size for forbidden words. The paper also counts the exact padding states.\\[4pt]
\href{https://github.com/openai/math/blob/25d68c071b4859f800ddbe07a3d51f37830104d2/lean/OAI/NumberTheory/TwoPoint/Walks/CanonicalCorrelationDeletion.lean#L69}{\texttt{canonical\_\allowbreak{}weighted\_\allowbreak{}correlation\_\allowbreak{}deletion}} & \S6.2, (28) & G 4.6. Splitting the deletion cost between the two endpoints precedes the row substitution.\\[4pt]
\href{https://github.com/openai/math/blob/25d68c071b4859f800ddbe07a3d51f37830104d2/lean/OAI/NumberTheory/TwoPoint/Walks/CanonicalShiftedDeletion.lean#L177}{\texttt{BravermanDepth22Input.\allowbreak{}eventually\_\allowbreak{}canonical\_\allowbreak{}shifted\_\allowbreak{}source\_\allowbreak{}deletion}} & \S6.2, (28) & Related shifted source bound. We compare the nonnegative costs over $n$ and prove the stronger vertex tail separately.\\[4pt]
\newpage
\declgroup{Density definitions used in Lemma 6.2}
\href{https://github.com/openai/math/blob/25d68c071b4859f800ddbe07a3d51f37830104d2/lean/OAI/NumberTheory/TwoPoint/Bounds/PrimeSupplyScale.lean#L13}{\texttt{primeSupplyCount}} & \S1, (3) & Number of slots. Lean numbers them from zero.\\[10pt]
\href{https://github.com/openai/math/blob/25d68c071b4859f800ddbe07a3d51f37830104d2/lean/OAI/NumberTheory/TwoPoint/Bounds/PrimeSupplyGeometry.lean#L14}{\texttt{primeSupplyEndpoint}}\par \href{https://github.com/openai/math/blob/25d68c071b4859f800ddbe07a3d51f37830104d2/lean/OAI/NumberTheory/TwoPoint/Bounds/PrimeSupplyGeometry.lean#L17}{\texttt{centeredPrimeSupply}}\par \href{https://github.com/openai/math/blob/25d68c071b4859f800ddbe07a3d51f37830104d2/lean/OAI/NumberTheory/TwoPoint/Bounds/PrimeSupplyGeometry.lean#L21}{\texttt{paddingPrimeSupply}} & \S\S1, 4, (8) & Logarithmic endpoints, centered supply and padding primes with empty exclusion set.\\[10pt]
\href{https://github.com/openai/math/blob/25d68c071b4859f800ddbe07a3d51f37830104d2/lean/OAI/NumberTheory/TwoPoint/Fourier/ModFivePrimeBands.lean#L27}{\texttt{modFivePrimeBand}} & \S1, Lemma 6.2 & The interval is open on the left. The choice of $L$ removes all endpoint coincidences.\\[10pt]
\href{https://github.com/openai/math/blob/25d68c071b4859f800ddbe07a3d51f37830104d2/lean/OAI/NumberTheory/TwoPoint/Fourier/ModFivePrimes.lean#L25}{\texttt{ModFivePrime}}\par \href{https://github.com/openai/math/blob/25d68c071b4859f800ddbe07a3d51f37830104d2/lean/OAI/NumberTheory/TwoPoint/Fourier/ModFivePrimes.lean#L30}{\texttt{modFivePrimesUpTo}}\par \href{https://github.com/openai/math/blob/25d68c071b4859f800ddbe07a3d51f37830104d2/lean/OAI/NumberTheory/TwoPoint/Fourier/ModFivePrimes.lean#L39}{\texttt{deletedModFivePrimes}} & \S4, (8) & Prime class and upper cutoff defining $\mathcal Q$.\\[10pt]
\href{https://github.com/openai/math/blob/25d68c071b4859f800ddbe07a3d51f37830104d2/lean/OAI/NumberTheory/TwoPoint/Bounds/PaddingBinCoverage.lean#L16}{\texttt{paddingBinIndices}}\par \href{https://github.com/openai/math/blob/25d68c071b4859f800ddbe07a3d51f37830104d2/lean/OAI/NumberTheory/TwoPoint/Bounds/PaddingBinCoverage.lean#L43}{\texttt{PaddingPairEligible}} & \S5, (16) & Allowed integer bins and padding eligibility for the block trace.\\[10pt]
\href{https://github.com/openai/math/blob/25d68c071b4859f800ddbe07a3d51f37830104d2/lean/OAI/NumberTheory/TwoPoint/Bounds/PaddingBinSquare.lean#L60}{\texttt{paddingBin}} & \S5, (16) & The floor of $\log(db)/\eta$ selects exactly the stated half-open bin.\\[10pt]
\href{https://github.com/openai/math/blob/25d68c071b4859f800ddbe07a3d51f37830104d2/lean/OAI/NumberTheory/TwoPoint/Walks/RetainedDivisorMass.lean#L17}{\texttt{retainedPrimeDivisors}} & \S\S5, 6.2 & Subset products give all squarefree padding divisors, including $1$.\\[10pt]
\href{https://github.com/openai/math/blob/25d68c071b4859f800ddbe07a3d51f37830104d2/lean/OAI/NumberTheory/TwoPoint/Bounds/PrimeTuplePool.lean#L73}{\texttt{boundedPaddingDivisors}}\par \href{https://github.com/openai/math/blob/25d68c071b4859f800ddbe07a3d51f37830104d2/lean/OAI/NumberTheory/TwoPoint/Bounds/PrimeTuplePool.lean#L76}{\texttt{primeFamilyPairs}} & Lemma 6.2 & The bounded set imposes $\omega(b)\le H$. The pair filter adds the bin test.\\[10pt]
\href{https://github.com/openai/math/blob/25d68c071b4859f800ddbe07a3d51f37830104d2/lean/OAI/NumberTheory/TwoPoint/Bounds/ActualPrimeFamily.lean#L15}{\texttt{centeredPrimeBands}}\par \href{https://github.com/openai/math/blob/25d68c071b4859f800ddbe07a3d51f37830104d2/lean/OAI/NumberTheory/TwoPoint/Bounds/ActualPrimeFamily.lean#L40}{\texttt{actualProhibitedPrimeFamily}} & Lemma 6.2 & Assemble the bands and eligible pairs for the prohibited-word family.\\[10pt]
\href{https://github.com/openai/math/blob/25d68c071b4859f800ddbe07a3d51f37830104d2/lean/OAI/NumberTheory/TwoPoint/Bounds/ActualPrimeMatrix.lean#L15}{\texttt{canonicalTraceFamily}} & Lemma 6.2 & The trace family passes $H=\lfloor100\log L\rfloor$ to the pair construction.\\[10pt]
\href{https://github.com/openai/math/blob/25d68c071b4859f800ddbe07a3d51f37830104d2/lean/OAI/NumberTheory/TwoPoint/Bounds/ActualPaddingWeights.lean#L15}{\texttt{actualPaddingDegree}}\par \href{https://github.com/openai/math/blob/25d68c071b4859f800ddbe07a3d51f37830104d2/lean/OAI/NumberTheory/TwoPoint/Bounds/ActualPaddingWeights.lean#L18}{\texttt{actualPaddingWeight}}\par \href{https://github.com/openai/math/blob/25d68c071b4859f800ddbe07a3d51f37830104d2/lean/OAI/NumberTheory/TwoPoint/Bounds/ActualPaddingWeights.lean#L21}{\texttt{actualPaddingVertex}}\par \href{https://github.com/openai/math/blob/25d68c071b4859f800ddbe07a3d51f37830104d2/lean/OAI/NumberTheory/TwoPoint/Bounds/ActualPaddingWeights.lean#L24}{\texttt{actualPaddingCoefficient}}\par \href{https://github.com/openai/math/blob/25d68c071b4859f800ddbe07a3d51f37830104d2/lean/OAI/NumberTheory/TwoPoint/Bounds/ActualPaddingWeights.lean#L71}{\texttt{actualPaddingDegreeCut}} & \S6.2, (29) & The denominator uses the full weight $5^{N(x)}$ at a site before taking its square root. The divisor coefficient is $4^{\omega(b)}$. The original vertex cutoff is $400\log L$.\\[10pt]
\href{https://github.com/openai/math/blob/25d68c071b4859f800ddbe07a3d51f37830104d2/lean/OAI/NumberTheory/TwoPoint/Bounds/ShiftedIntegerPaths.lean#L85}{\texttt{maskedSignedIntegerWeight}} & Lemma 6.2 & Apply survival tests to both endpoints.\\[10pt]
\href{https://github.com/openai/math/blob/25d68c071b4859f800ddbe07a3d51f37830104d2/lean/OAI/NumberTheory/TwoPoint/Bounds/IntegerShiftWords.lean#L14}{\texttt{signedIntegerWeight}} & \S6.2, (29) & Orient the step before evaluating its weight.\\[10pt]
\href{https://github.com/openai/math/blob/25d68c071b4859f800ddbe07a3d51f37830104d2/lean/OAI/NumberTheory/TwoPoint/Bounds/IntegerEdges.lean#L27}{\texttt{paddingDensity}}\par \href{https://github.com/openai/math/blob/25d68c071b4859f800ddbe07a3d51f37830104d2/lean/OAI/NumberTheory/TwoPoint/Bounds/IntegerEdges.lean#L32}{\texttt{integerEdgeKeep}}\par \href{https://github.com/openai/math/blob/25d68c071b4859f800ddbe07a3d51f37830104d2/lean/OAI/NumberTheory/TwoPoint/Bounds/IntegerEdges.lean#L38}{\texttt{directedIntegerEdge}} & Lemma 6.2, (29)--(30) & Identify the density, endpoint tests and directed entry. The two densities agree on the support of $\mathsf P_H$.\\[10pt]
\href{https://github.com/openai/math/blob/25d68c071b4859f800ddbe07a3d51f37830104d2/lean/OAI/NumberTheory/TwoPoint/Bounds/ActualBlockTrace.lean#L26}{\texttt{ModFiveThetaInput.\allowbreak{}eventually\_\allowbreak{}actual\_\allowbreak{}block\_\allowbreak{}trace}} & Lemma 6.2, \S7.2 & The concrete instance specifies the divisor set and weights. Its bound uses $2e^{150}$ and cannot certify $C_2=2.83$.\\[10pt]
\newpage
\declgroup{Centering and exceptional words in the product model}
\href{https://github.com/openai/math/blob/25d68c071b4859f800ddbe07a3d51f37830104d2/lean/OAI/NumberTheory/TwoPoint/Walks/ProhibitedTraceTerms.lean#L49}{\texttt{prohibited\_\allowbreak{}centering\_\allowbreak{}bound}} & \S7.2 & G 5.5. Majorize the centered expectation by summing over subsets of nonsingleton slots.\\[10pt]
\href{https://github.com/openai/math/blob/25d68c071b4859f800ddbe07a3d51f37830104d2/lean/OAI/NumberTheory/TwoPoint/Bounds/MixedDifference.lean#L163}{\texttt{FiniteLaw.\allowbreak{}mixed\_\allowbreak{}centering\_\allowbreak{}bound}}\par \href{https://github.com/openai/math/blob/25d68c071b4859f800ddbe07a3d51f37830104d2/lean/OAI/NumberTheory/TwoPoint/Bounds/MixedDifference.lean#L208}{\texttt{abs\_\allowbreak{}mixedDifference\_\allowbreak{}le}} & \S7.2 & Integrate singleton coordinates and bound the mixed difference by $2^{S_1}$.\\[10pt]
\href{https://github.com/openai/math/blob/25d68c071b4859f800ddbe07a3d51f37830104d2/lean/OAI/NumberTheory/TwoPoint/Walks/ManyUnlitDecay.lean#L56}{\texttt{eventually\_\allowbreak{}many\_\allowbreak{}unlit\_\allowbreak{}total}} & \S7.2 & G 5.6. Numerical decay after supplying the crude cost and extra reciprocals.\\[10pt]
\href{https://github.com/openai/math/blob/25d68c071b4859f800ddbe07a3d51f37830104d2/lean/OAI/NumberTheory/TwoPoint/Bounds/RandomPrimeRank.lean#L110}{\texttt{random\_\allowbreak{}prime\_\allowbreak{}rank\_\allowbreak{}bound}} & \S7.2 & G 6.1. Bound the simultaneous divisibilities using a nonsingular integer minor and independent reciprocal-prime draws.\\[10pt]
\href{https://github.com/openai/math/blob/25d68c071b4859f800ddbe07a3d51f37830104d2/lean/OAI/NumberTheory/TwoPoint/Walks/ColumnHighRankTraceTotal.lean#L13}{\texttt{eventually\_\allowbreak{}prohibited\_\allowbreak{}column\_\allowbreak{}high\_\allowbreak{}rank\_\allowbreak{}total}} & \S7.2 & G 6.2. Related estimate for a high-rank column. We invoke the paper's aggregate bound.\\[10pt]
\href{https://github.com/openai/math/blob/25d68c071b4859f800ddbe07a3d51f37830104d2/lean/OAI/NumberTheory/TwoPoint/Walks/WitnessCover.lean#L177}{\texttt{mixedDifference\_\allowbreak{}private\_\allowbreak{}witnesses}} & \S7.2 & G 6.3. A common configuration with a private marked coordinate for each selected witness.\\[10pt]
\href{https://github.com/openai/math/blob/25d68c071b4859f800ddbe07a3d51f37830104d2/lean/OAI/NumberTheory/TwoPoint/Bounds/ActiveLabels.lean#L271}{\texttt{MinimalWord.\allowbreak{}active\_\allowbreak{}dichotomy\_\allowbreak{}of\_\allowbreak{}squarefree}} & \S7.2 & G 6.4. Active-label dichotomy for a minimal word with squarefree tuples.\\[10pt]
\href{https://github.com/openai/math/blob/25d68c071b4859f800ddbe07a3d51f37830104d2/lean/OAI/NumberTheory/TwoPoint/Bounds/SingletonDecay.lean#L119}{\texttt{eventually\_\allowbreak{}singleton\_\allowbreak{}total}} & \S7.2 & G 6.5. Numerical decay once the witness savings are available. The selection and elimination arguments are external inputs.\\[10pt]
\declgroup{Geometry, summation and spectral compression}
\href{https://github.com/openai/math/blob/25d68c071b4859f800ddbe07a3d51f37830104d2/lean/OAI/NumberTheory/TwoPoint/Walks/BlockGeometry.lean#L109}{\texttt{block\_\allowbreak{}occurrence\_\allowbreak{}intervals}}\par \href{https://github.com/openai/math/blob/25d68c071b4859f800ddbe07a3d51f37830104d2/lean/OAI/NumberTheory/TwoPoint/Walks/BlockGeometry.lean#L139}{\texttt{block\_\allowbreak{}nonzero\_\allowbreak{}subintervals}} & \S7.2 & G 7.1. Each prime occupies an interval in a perfect block. No nonempty subinterval has zero displacement.\\[10pt]
\href{https://github.com/openai/math/blob/25d68c071b4859f800ddbe07a3d51f37830104d2/lean/OAI/NumberTheory/TwoPoint/Walks/GoodWordForest.lean#L31}{\texttt{good\_\allowbreak{}word\_\allowbreak{}column\_\allowbreak{}cover}} & \S7.2 & G 7.2. Cover a surviving low-rank word by column codes independently of the numerical padding.\\[10pt]
\href{https://github.com/openai/math/blob/25d68c071b4859f800ddbe07a3d51f37830104d2/lean/OAI/NumberTheory/TwoPoint/Walks/ColumnCodeUniverse.lean#L45}{\texttt{eventually\_\allowbreak{}budget\_\allowbreak{}column\_\allowbreak{}code\_\allowbreak{}card}}\par \href{https://github.com/openai/math/blob/25d68c071b4859f800ddbe07a3d51f37830104d2/lean/OAI/NumberTheory/TwoPoint/Walks/ColumnCodeUniverse.lean#L95}{\texttt{eventually\_\allowbreak{}budget\_\allowbreak{}column\_\allowbreak{}array\_\allowbreak{}card}} & \S7.2 & Single-column and array counts. The bound $e^{64kJ}$ does not give the refined $2^{2Jk+o(Jk)}$ count proved here.\\[10pt]
\href{https://github.com/openai/math/blob/25d68c071b4859f800ddbe07a3d51f37830104d2/lean/OAI/NumberTheory/TwoPoint/Bounds/IntegerEdges.lean#L102}{\texttt{retainedPaddingAtom\_\allowbreak{}sum\_\allowbreak{}le}} & \S7.2 & G 7.3. Compare the one-step bound $K$. We iterate it with the full density and the original endpoint tests.\\[10pt]
\href{https://github.com/openai/math/blob/25d68c071b4859f800ddbe07a3d51f37830104d2/lean/OAI/NumberTheory/TwoPoint/Bounds/PrimeFamilyGraph.lean#L48}{\texttt{primeFamilyGraphOperator\_\allowbreak{}norm\_\allowbreak{}le}}\par \href{https://github.com/openai/math/blob/25d68c071b4859f800ddbe07a3d51f37830104d2/lean/OAI/NumberTheory/TwoPoint/Bounds/PrimeFamilyGraph.lean#L74}{\texttt{primeFamilyGraphOperator\_\allowbreak{}square\_\allowbreak{}sum}} & \S\S6.2, 7.3 & G 8.2. Individual operator bound and square sum on the degree projection.\\[10pt]
\href{https://github.com/openai/math/blob/25d68c071b4859f800ddbe07a3d51f37830104d2/lean/OAI/NumberTheory/TwoPoint/Bounds/SpectralTransfer.lean#L117}{\texttt{noncommuting\_\allowbreak{}spectral\_\allowbreak{}transfer\_\allowbreak{}max}} & \S7.3, (23) & G 8.1. Transfer from the nonbacktracking spectral radius with factor $3$.\\[10pt]
\href{https://github.com/openai/math/blob/25d68c071b4859f800ddbe07a3d51f37830104d2/lean/OAI/NumberTheory/TwoPoint/Bounds/ActualAffineCompression.lean#L27}{\texttt{ModFiveThetaInput.\allowbreak{}eventually\_\allowbreak{}actual\_\allowbreak{}affine\_\allowbreak{}compression\_\allowbreak{}uniform}} & \S7.3, (23) & G 8.3. Related compression for affine origins. The row sampling and eventual constant $2.84$ are justified here.\\[10pt]
\end{longtable}
\endgroup

\end{document}